\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\U}{\mathbb{U}}
\newcommand{\Qlaw}{\mathbb{Q}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\pmk}{\mathfrak{m}}
\newcommand{\Ent}{\mathsf{H}}
\newcommand{\Fac}{\mathcal{F}}
\newcommand{\jc}{\bar{\jmath}}
\DeclareMathOperator{\Col}{Col}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\inj}{inj}
\DeclareMathOperator{\homm}{hom}

\newcommand{\op}{\mathrm{op}}
\newcommand{\Nr}{\mathcal N}
\newcommand{\OF}[1]{\cite[#1]{OF}}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics}}

\pdftrailerid{}
\hypersetup{pdftitle={An asymptotic formula for the number of 2-factorizations of the complete graph},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Counting 2-factorizations]{An asymptotic formula for the number of\\ 2-factorizations of the complete graph}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
A $2$-factorization of the complete graph $K_{2n+1}$ is a partition of its edges into $n$ spanning $2$-regular graphs. We prove that the number of $2$-factorizations with numbered factors is
\[
 (1+o(1))\,\e^{-35/48}\,2^{n}\Bigl(\frac{2n+1}{\pi}\Bigr)^{n/2}\e^{-3n/4}\,\bigl((2n)!\bigr)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{2n+1}.
\]
The leading exponential order was known from recent work of Lee. The proof follows the method of our article on one-factorizations, much of which goes back to a preprint of Mira on Latin squares: a uniformly random factorization is compared, through relative entropy, with the one obtained by removing random $2$-factors one after another. The formula has been proved in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem and the result}
A \emph{$2$-factor} of a graph is a spanning subgraph in which every vertex has degree two, that is, a collection of disjoint cycles covering all vertices. The complete graph on $N=2n+1$ vertices can be partitioned into $n$ $2$-factors, and we ask in how many ways. The vertices are labelled and the factors are numbered $1,\dots,n$; we write $\Col(K_N)$ for the number of such \emph{ordered $2$-factorizations}. The number of factorizations without an order on the factors is $\Col(K_N)/n!$. Let $\pmk=\pmk(N)$ be the number of $2$-factors of $K_N$.

\begin{maintheorem}\label{thm:main}
As $n\to\infty$, with $N=2n+1$,
\begin{equation}\label{eq:main}
 \Col(K_N)\sim\e^{-5/12}\,(2\pmk)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{N}
 \sim\e^{-35/48}\,2^{n}\Bigl(\frac{N}{\pi}\Bigr)^{n/2}\e^{-3n/4}\,\bigl((2n)!\bigr)^{n}\Bigl(\frac{n!}{n^n}\Bigr)^{N}.
\end{equation}
\end{maintheorem}

The statement is asymptotic; no rate of convergence and no explicit range of $n$ is claimed.

\subsection{Small cases}
Table~\ref{tab:values} gives the exact numbers up to $K_{11}$, obtained by computer enumeration, and compares them with the two expressions in \eqref{eq:main}. The table checks conventions and constants; it is not evidence for the rate of convergence.

\begin{table}[ht]
\centering
\begin{tabular}{r r r c c}
\toprule
$N$ & $\pmk$ & $\Col(K_N)$ & $\Col/\text{first}$ & $\Col/\text{second}$\\
\midrule
3 & 1 & 1 & 0.7584 & 1.1229\\
5 & 12 & 12 & 1.0113 & 0.9731\\
7 & 465 & 13950 & 0.9830 & 1.0325\\
9 & 30016 & 4714536960 & 0.9843 & 1.0113\\
11 & 3026655 & 1418392210929750000 & 0.9889 & 1.0112\\
\bottomrule
\end{tabular}
\medskip
\caption{Exact numbers of ordered $2$-factorizations of $K_N$, and their quotients by the first expression (with the exact value of $\pmk$) and by the second expression in \eqref{eq:main}.}\label{tab:values}
\end{table}

Franek and Rosa \cite{FrRo} classified the $2$-factorizations of $K_9$. The orders of the automorphism groups listed there give $198\,253\,440$ factorizations without an order on the factors, whereas Table~\ref{tab:values} gives $\Col(K_9)/4!=196\,439\,040$; the difference is $5\cdot9!$. Our value was confirmed by independent computer counts, and we do not know the reason for the discrepancy.

\subsection{Earlier work}
Lee \cite[Corollary~1.2]{Lee} proved that every $2r$-regular graph on $N$ vertices has $\bigl((1+o_r(1))\,2r/\e^{2}\bigr)^{rN}$ ordered $2$-factorizations. With $r=n$ this gives the leading exponential order of $\Col(K_N)$. Theorem~\ref{thm:main} determines the number up to a factor $1+o(1)$. To our knowledge no such equivalent had been proved; this statement rests on a search of arXiv and of the works citing the main references, which cannot be exhaustive.

A Hamiltonian decomposition is a $2$-factorization in which every factor is a single cycle. Glebov, Luria and Sudakov \cite{GLS} showed that $K_N$ has $N^{(1+o(1))N^2/2}$ Hamiltonian decompositions; this determines the logarithm of their number to first order. For oriented graphs see Ferber, Long and Sudakov \cite{FLS}. Ferber, Haenni and Jain \cite{FHJ} studied the probability that several random Hamilton cycles are edge-disjoint, a question parallel to Lemma~\ref{lem:smallcounts} below.

A neighbouring work, independent of this one, is a draft of Lyu \cite{Lyu} dated 22 December 2026 and not peer reviewed. It states that for every sequence of degrees $d\ge3$ with $md$ even, a random $d$-regular graph on $m$ vertices has with high probability a Hamiltonian decomposition (together with a perfect matching when $d$ is odd); its new argument compares the degrees $d$ and $d-2$ by removing a Hamilton cycle and bounds the variance of the number of Hamilton cycles. It concerns existence in random graphs, and we found in it no count of factorizations of $K_N$.

Hasheminezhad and McKay \cite{HM} studied partitions of $K_N$ into regular factors of prescribed degrees and conjectured an asymptotic formula when the number of factors is small compared with $N$; here there are $n$ factors, outside that range. Their work also gives the number of families of a few disjoint factors of small degree. For a random regular graph of \emph{fixed} degree, the number of $2$-factors was studied by Robalewska \cite{Rob} and the number of $k$-factors by Adler and Haber \cite{AH1}; the latter authors also study the number of cycles in a random $2$-factor of such a graph \cite{AH2}. Cumulant expansions for counting factors are developed by Isaev and McKay \cite{IM}.

The bipartite analogue of the problem is the enumeration of Latin squares, for which proofs of an asymptotic formula were announced in December 2026 by Mineev \cite{Mineev} and by Mira \cite{Mira}.

\subsection{Relation with the article on one-factorizations}
The method is that of our article \cite{OF} on one-factorizations of $K_{2n}$. The structure of the proof, and several of its arguments, go back to Mira \cite{Mira}, who treats Latin squares, through \cite{OF}; see Section~2.6 of version~3 of \cite{OF} for the details. Here this concerns the comparison of $\Col(K_N)$ with a product of mean numbers of factors, the comparison of consecutive degrees (Lemma~\ref{lem:coupling}), the comparison of logarithms through repeated colours (Proposition~\ref{prop:comp}), the cluster expansion and the reduction to finitely many subgraph counts (Sections~\ref{sec:zerofree} and~\ref{sec:shape}), the treatment of the last steps by early blocks (Section~\ref{sec:entropy}) and the scheme of the evaluation (Section~\ref{sec:evaluation}). The Gaussian identity used in the cluster expansion is due to Divoux and Wang \cite{DW}. The credit is repeated where each argument is used. We have not checked the proofs of \cite{Mira}, and we do not use any of its statements.

Several statements of \cite{OF} concern random regular graphs and are used here directly; they are listed in Section~\ref{ss:borrowed}. The new ingredients are those which come from replacing a perfect matching by a $2$-factor: a Gaussian representation with two fields for the number of $2$-factors, the form of the Taylor coefficients of the corresponding polynomial, a second moment with loops and double edges, and the evaluation of the constant.

\emph{Version~2.} The attribution to \cite{Mira} and \cite{DW} has been completed (abstract, this section and Sections~\ref{sec:moments} to~\ref{sec:concentration} and~\ref{sec:comparison} to~\ref{sec:evaluation}). Version~1 (\href{https://doi.org/10.5281/zenodo.25601442}{doi:10.5281/zenodo.25601442}) understated it: it mentioned only the overall plan of the upper bound. The mathematical statements and their proofs are unchanged.

\section{Notation and plan of the proof}\label{sec:overview}

\subsection{Notation}
All graphs are simple and labelled on $[N]=\{1,\dots,N\}$, unless multigraphs are mentioned. Throughout
\[
 N=2n+1,\qquad d=N-1=2n,\qquad b=\lfloor N^{1/200}\rfloor .
\]
The colours of a factorization are $2$-factors. Hence only even degrees occur, and $j$ always denotes \emph{half} a degree: a graph of degree $2j$ has density $p=j/n=2j/d$. We write $\mu_r$ for the uniform law on $r$-regular graphs on $[N]$, $\E_{r}$ for the corresponding expectation and $\Nr_r$ for the number of these graphs; they exist when $Nr$ is even and $0\le r\le d$.

For a $2j$-regular graph $G$ let $Z(G)$ be the number of $2$-factors of $G$ and $\Col(G)$ the number of its ordered $2$-factorizations. Put $\pmk=Z(K_N)$ and
\[
 z_{2j}=\E_{2j}Z,\qquad P_j=\prod_{i=1}^jz_{2i},\qquad f_j(G)=\Col(G)/P_j .
\]
We write $a\sim b$ if $a/b\to1$. All $O(\cdot)$ and $o(\cdot)$ refer to $N\to\infty$.

\subsection{Plan}
Remove from $K_N$ a uniformly random $2$-factor, then a random $2$-factor of what remains, and so on; call $\Qlaw$ the law of this construction and $G_j$ the graph of degree $2j$ which remains after $n-j$ steps. If the number of $2$-factors of $G_j$ were always close to its mean $z_{2j}$ over all $2j$-regular graphs, $\Col(K_N)$ would be close to the product $P_n$. The proof has two parts.

\emph{First part: $\Col(K_N)\sim P_n$.} We need: the concentration of $Z(G)$ under $\mu_{2j}$ for $j\ge b$ (Section~\ref{sec:concentration}); the fact that $f_k$ is close to $1$ in mean square when $k\to\infty$, $k\le 2b$ (Section~\ref{sec:block}); a comparison, on average, of $\log Z$ for the union of $j$ colours of a given factorization with $\log z_{2j}$ (Section~\ref{sec:comparison}). These are combined through relative entropy in Section~\ref{sec:entropy}. Concentration and comparison rest on a polynomial $W_H(t)$ whose value at $t=1$ is essentially $Z(H)$ and which has no zero on a large disc (Sections~\ref{sec:zerofree} and~\ref{sec:shape}).

\emph{Second part: $P_n$.} By complementation only the $z_{2j}$ with $2j\ge n$ are needed, together with one number of regular graphs of degree close to $n$ (Section~\ref{sec:evaluation}).

\subsection{What is taken from the article on one-factorizations}\label{ss:borrowed}
The numbering below is that of versions~2 and~3 of \cite{OF}; there $N$ is even and $d=N-1$. What these statements and arguments owe to earlier work is indicated in the sections where they are used. The following are used here.
\begin{itemize}
\item \OF{Lemma~3.1 and (3.1)}, on perfect matchings of $K_m$, $m$ even, avoiding a sparse graph (used in Section~\ref{sec:block}).
\item The facts on the function $\log\per x-\|x\|^2/(2K)$ established in the proof of \OF{Lemma~4.4}, which rests on \OF{Lemma~4.3} (Section~\ref{sec:block}; the range of $K$ is checked there).
\item \OF{Lemma~6.2} and \OF{equation~(7.3)} (Sections~\ref{sec:moments} and~\ref{sec:zerofree}).
\item The arguments of \OF{Lemma~7.6} (Section~\ref{sec:shape}) and of \OF{Lemma~10.1 and Lemma~10.3} (Section~\ref{sec:entropy}; Lemma~10.3 is used at degree $2b$ and for $N$ odd).
\item The statements on random regular graphs of Proposition~\ref{prop:OF} below (Section~\ref{sec:moments}; the parity of $N$ is discussed there).
\item The forest interpolation formula \OF{(7.6)} (Section~\ref{sec:zerofree}) and the summation \OF{(9.4)} (Section~\ref{sec:concentration}).
\end{itemize}

\section{Elementary counting}\label{sec:counting}

\subsection{2-factors avoiding a sparse graph}
\begin{lemma}\label{lem:edge}
Let $A$ be a graph on $[N]$ of maximum degree at most $l=o(N)$, and let $F$ be a uniform $2$-factor of $K_N$ among those which avoid $A$.
\begin{enumerate}
\item If $S$ is a set of a bounded number of edges and $xy\notin S$ is not in $A$, then $\PP(S\cup\{xy\}\subset F)\le\frac2N\bigl(1+O(\frac{l+1}N)\bigr)\PP(S\subset F)$.
\item For every edge $xy\notin A$, $\PP(xy\in F)=\frac2N\bigl(1+O(\frac{l+1}N)\bigr)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Allowed $2$-factors exist, since the complement of $A$ has a Hamilton cycle by Dirac's theorem.

(1) Let $F\supset S\cup\{xy\}$. Choose an oriented edge $uv$ of $F$ ($2N$ choices) with $u,v$ not ends of an edge of $S\cup\{xy\}$, with $ux,vy\notin A$ and $ux,vy\notin F$. Replacing the edges $xy,uv$ by $xu,yv$ gives an allowed $2$-factor $F'$ which contains $S$ and not $xy$. At most $O(l+1)$ choices are excluded. In $F'$ the vertex $u$ is a neighbour of $x$ and $v$ is a neighbour of $y$, so $F'$ arises at most $4$ times. Hence $(2N-O(l+1))\,\#\{F\supset S\cup\{xy\}\}\le4\,\#\{F'\supset S,\ xy\notin F'\}$.

(2) The upper bound follows from (1). For the lower bound let $F'$ be allowed with $xy\notin F'$, let $u$ be a neighbour of $x$ and $v$ a neighbour of $y$ ($4$ choices). Replacing $xu,yv$ by $xy,uv$ gives an allowed $2$-factor containing $xy$, unless $u=v$, or $uv\in A$, or $uv\in F'$. By (1), applied repeatedly, $k$ prescribed edges lie in $F'$ with probability $O(N^{-k})$. So the expected numbers of pairs $(u,v)$ of the three excluded kinds are at most $N\cdot O(N^{-2})$, $Nl\cdot O(N^{-2})$ and $N^2\cdot O(N^{-3})$. A $2$-factor $F\ni xy$ arises at most $2N$ times (choose the oriented edge $uv$). Hence $4\bigl(1-O(\frac{l+1}N)\bigr)\PP(xy\notin F)\le 2N\,\PP(xy\in F)$, and $\PP(xy\notin F)=1-O(1/N)$.
\end{proof}

Excluding edges one at a time gives: if $A$ has $m_0$ edges and maximum degree at most $l=o(N)$, a uniform $2$-factor of $K_N$ avoids $A$ with probability
\begin{equation}\label{eq:avoid}
 \exp\Bigl(-\frac{2m_0}{N}+O\Bigl(\frac{m_0(l+1)}{N^2}\Bigr)\Bigr).
\end{equation}

We shall also need an upper bound for sets of edges of any size.

\begin{lemma}\label{lem:allsizes}
Let $F$ be a uniform $2$-factor of $K_N$. For all large $N$ and every set $S$ of edges, $\PP(S\subset F)\le(6/N)^{|S|}$.
\end{lemma}
\begin{proof}
Let $k=|S|$; we may assume that some $2$-factor contains $S$. If $k\le N/16$ we argue as in Lemma~\ref{lem:edge}(1), with $A$ empty, adding the edges of $S$ one at a time: the oriented edge $uv$ must avoid the at most $2k$ ends and satisfy $ux,vy\notin F$, which excludes at most $8k+16\le N$ of the $2N$ choices. So each edge costs a factor at most $4/N$.

Let $k>N/16$. Orient each cycle of each $2$-factor $F\supset S$ according to a fixed rule; this gives an injective map from these $2$-factors to permutations of $[N]$. The permutation contains each component of $S$ in one of two orientations, and once these are chosen ($\le2^k$ ways) $k$ of its values are prescribed. Hence $\#\{F\supset S\}\le2^k(N-k)!$. By \eqref{eq:pmk} below, $\pmk\ge cN!/\sqrt N$, and $(N-k)!/N!\le(\e/N)^k$. So $\PP(S\subset F)\le c^{-1}\sqrt N(2\e/N)^k\le(6/N)^k$, as $k>N/16$.
\end{proof}

The number of $2$-factors of $K_N$ is classical: since $\pmk(N)/N!$ is the coefficient of $x^N$ in $\e^{-x/2-x^2/4}(1-x)^{-1/2}$,
\begin{equation}\label{eq:pmk}
 \pmk=\frac{N!\,\e^{-3/4}}{\sqrt{\pi N}}\Bigl(1-\frac5{8N}+O(N^{-2})\Bigr).
\end{equation}
Indeed $\e^{-x/2-x^2/4}(1-x)^{-1/2}=\e^{-3/4}\bigl\{(1-x)^{-1/2}+(1-x)^{1/2}\bigr\}+(1-x)^{3/2}h(x)$ with $h$ entire. The coefficients of $x^N$ in the two main terms are $\binom{2N}N4^{-N}=(\pi N)^{-1/2}(1-\frac1{8N}+O(N^{-2}))$ and $-\binom{2N}N4^{-N}/(2N-1)$, and that of the last term is $O(N^{-5/2})$.

\subsection{Dense graphs, incidences, small degrees}
\begin{lemma}\label{lem:nearcomplete}
Uniformly for $0\le\jc\le N^{1/4}$, with $j=n-\jc$, every $2j$-regular graph $G$ satisfies
\[
 Z(G)=\pmk\exp\bigl(-2\jc+O(\jc^{\,2}/N)\bigr),\qquad\text{hence}\qquad\Bigl|\frac{Z(G)}{z_{2j}}-1\Bigr|\le\frac{C\jc^{\,2}}N .
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:avoid} to the complement of $G$, which has degree $2\jc$ and $N\jc$ edges. The mean $z_{2j}$ has the same form.
\end{proof}

Count pairs (a $2j$-regular graph, a $2$-factor $F$ in it). Removing $F$ leaves a graph $G'$ of degree $2j-2$, and $F$ is a $2$-factor of the complement of $G'$, which has degree $2n-2j+2$. Hence
\begin{equation}\label{eq:inc}
 \Nr_{2j}\,z_{2j}=\Nr_{2j-2}\,z_{2n-2j+2},\qquad\text{so}\qquad\Nr_{2k}\,P_k=\prod_{i=1}^kz_{2n-2i+2}.
\end{equation}
Let $C_k=\sum_G\Col(G)$, the sum over $2k$-regular graphs; it is the number of ordered $k$-tuples of disjoint $2$-factors of $K_N$.

\begin{lemma}\label{lem:smallcounts}
Uniformly for $1\le k\le 2b$,
\begin{equation}\label{eq:ck}
 C_k=\pmk^{k}\exp\bigl(-k(k-1)+O(k^3/N)\bigr),\qquad\Nr_{2k}P_k=C_k(1+o(1)),
\end{equation}
and
\begin{equation}\label{eq:mk}
 \Nr_{2k}=\frac{(2Nk-1)!!}{(2k)!^N}\exp\Bigl(-\frac{4k^2-1}{4}+o(1)\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
When $i$ disjoint $2$-factors have been chosen, the next one avoids a $2i$-regular graph with $Ni$ edges; \eqref{eq:avoid} gives $\pmk\exp(-2i+O(i^2/N))$ choices. Multiply over $i<k$. By \eqref{eq:inc} and Lemma~\ref{lem:nearcomplete}, $\Nr_{2k}P_k=\prod_{i=0}^{k-1}\pmk\exp(-2i+O(i^2/N))$. Formula \eqref{eq:mk} is the theorem of McKay and Wormald \cite{MW} for degrees $o(N^{1/2})$.
\end{proof}

\begin{remark}\label{rem:uniformtuple}
By the first part of the proof, the random construction gives to each ordered $k$-tuple of disjoint $2$-factors the probability $(1+O(k^3/N))/C_k$, for $k\le 2b$.
\end{remark}

\subsection{Inclusion in a 2-factor of a very dense graph}
\begin{lemma}\label{lem:matchprob}
Let $H$ be a $D$-regular graph on $[N]$ with $D\ge3N/4$, let $S$ be a set of a bounded number of edges, and $N$ large. A uniform $2$-factor of $H$ contains $S$ with probability at most $(8/N)^{|S|}$.
\end{lemma}
\begin{proof}
It suffices to prove $\PP(S\cup\{uv\}\subset F)\le\frac8N\PP(S\subset F)$. Let $S\cup\{uv\}\subset F$. Choose an oriented edge $xy$ of $F$ with $ux,vy\in H$, $ux,vy\notin F$, and $x,y$ not ends of $S\cup\{uv\}$. There are $2D$ oriented edges of $F$ with $ux\in H$, among which at most $2(N-D)$ have $vy\notin H$; so at least $4D-2N-O(1)\ge N/2$ choices are good. Replace $uv,xy$ by $ux,vy$. The new $2$-factor of $H$ contains $S$, and $x,y$ are neighbours of $u,v$ in it, so it arises at most $4$ times.
\end{proof}

\section{Random regular graphs: statements from the earlier article}\label{sec:moments}

For an edge $e$ of $K_N$ and a graph $G$ of law $\mu_r$ let $A_e=\ind_{\{e\in G\}}$, $p=r/d$ and $a_e=A_e-p$; for a set $H$ of edges let $a_H=\prod_{e\in H}a_e$. Put $p_*=\min(p,1-p)$, $r_*=\min(r,d-r)$, and let $A$ be the adjacency matrix of $G$, $\mathbf J$ the all-ones matrix and $V=A-p(\mathbf J-I)$. For a graph $F$ let $\inj(F,G)$ be the number of injective maps $\varphi$ from $V(F)$ to $[N]$ with $\varphi F\subset G$.

\begin{proposition}\label{prop:OF}
Let $N$ be any integer and $1\le r\le d-1$ with $Nr$ even. Constants depend only on the fixed graphs and integers named.
\begin{enumerate}
\item \OF{Proposition~5.1}: for a set $H$ of at most $k$ edges, $|\E_ra_H|\le Cp_*^{|H|}r_*^{-\lceil|H|/2\rceil}$.
\item \OF{Lemma~5.2}: if $F$ is a set of at most $N/16$ edges, then $\mu_r(F\subset G)\le(8p)^{|F|}$.
\item \OF{Lemma~5.3}: $\mu_r(\|V\|_{\op}>\tau)\le2\cdot9^NN^{N+2}\e^{-\tau^2/4}$ for $\tau>0$.
\item \OF{Lemma~5.6}: the expectation of a product of a bounded number of factors $a_e$ in which $m$ distinct edges occur, $u$ of them exactly once, is at most $Cp_*^mr_*^{-\lceil u/2\rceil}$ in absolute value.
\item \OF{Lemma~6.1}: if $F$ has $e$ edges and $\iota$ pairs of adjacent edges, then $\mu_r(F\subset G)=p^e\{1-\iota(\frac1r-\frac1d)+O(r^{-2})\}$.
\item \OF{Proposition~8.1}: if $F$ has $v$ vertices, $e$ edges, $\chi$ components, $v+1\le e+\chi$, and $|c|\le C_0N^{1-\chi}r^{-e}$, then $\Var_{\mu_r}(c\,\inj(F,G))\le Cr^{-3}$.
\end{enumerate}
\end{proposition}
\begin{proof}
For even $N$ these are the statements of \cite{OF} indicated, with $j=r$. Let $N$ be odd, so that $r$ is even (as $Nr$ is) and $1\le r\le d-1$. In \cite{OF} evenness of $N$ is a standing convention (there $N=2n$), and we go through the proofs of the six statements, and of the auxiliary Lemmas~5.4, 5.5 and~8.2 of \cite{OF}, with this convention removed. Two facts are used throughout. First, $p=r/d$ with $d=N-1$, so $p/r=1/d$ and $1/(pN)\le1/r$. Second, the complement of an $r$-regular graph is $(d-r)$-regular and $N(d-r)$ is even; hence complementation maps $\mu_r$ to $\mu_{d-r}$, and changes $a_e$ into $-a_e$; this reduces items (1) and (4) to $p\le\frac12$, while the other items are treated for all $p$. The one new case is $p=\frac12$, that is $r=d/2$, which cannot occur for even $N$.

\emph{Item (2)} (\OF{Lemma~5.2}). For $r\le N/8$ one exchanges the edges $uv,ab$ for $ua,vb$. The number of admissible oriented edges $ab$ is at least $Nr-2r(|U|+r)$, where $U$ is the set of at most $N/8$ vertices to be avoided, and each new graph arises at most $r^2$ times. Neither count involves parity, and $2r/N\le2p$. For $r>N/8$ the bound exceeds $1$. It follows as there that $\E|a_F|\le(9p)^{|F|}$.

\emph{Item (3)} (\OF{Lemma~5.3}). Under independent edges of probability $p$, the expected number of edges is $p\binom N2=Nr/2$. This is an integer, hence the mode, and it has probability at least $N^{-2}$. The comparison of degree sequences with the constant one moves one unit of degree at a time between two vertices and uses only that the constant sequence $(r,\dots,r)$ has the right sum. The rest is a net of $9^N$ points and Hoeffding's inequality.

\emph{Item (1)} (\OF{Proposition~5.1}). Here $p\le\frac12$; in \cite{OF} this reads $r\le n-1$, and we let $r\le d/2$ instead. The induction uses the following.
\begin{itemize}
\item The exchange of $\{uv,ab\}$ and $\{ua,vb\}$ is a bijection between $r$-regular graphs, and the resulting identity between moments involves only $p$ and $q=1-p$.
\item The row sums of $V$ vanish. This gives the two relations which express $\E[fa_{xa}]$ and $\E[fa_{ac}]$, for $a,c\notin V_0$, through edges inside $V_0$, for every $N$.
\item In \OF{Lemma~5.4} one needs $1/(N-|V_0|-1)\le2/(N-1)=2p/r$, true for $|V_0|\le N/4$.
\item In \OF{Lemma~5.5} and in the conclusion one needs $pq\ge p/2$, $pq\le p$ and $2p\le1$. All three hold at $p=\frac12$.
\item The last step uses $p,1/r\ge1/N$, a splitting of the vertices into a bounded number of equal sets, items (2) and (3), and the identity $a_e^2=(q-p)a_e+pq$.
\end{itemize}

\emph{Item (4)} (\OF{Lemma~5.6}). This is the identity $a_e^2=(q-p)a_e+pq$, which for $p\le\frac12$ gives $a_e^k=c_ka_e+c_k'$ with $|c_k|\le1$ and $|c_k'|\le p$, followed by item (1).

\emph{Item (5)} (\OF{Lemma~6.1}). The row sums give $\E[a_fa_g]=-pq/(N-2)$ for two adjacent edges; since the number of edges is the constant $p\binom N2$, one has $(\sum_fa_f)^2=0$, and hence $\E[a_fa_g]=2pq/((N-2)(N-3))$ for two disjoint edges. Sets of three or more edges are bounded by item (1), separately for $p\le\frac12$ and $p>\frac12$. No parity enters.

\emph{Item (6)} (\OF{Proposition~8.1}). One writes $\inj(F,G)$ through centred sums and applies \OF{Lemma~8.2}, an induction on the number of vertices of the pattern. A leaf is removed because the row of its neighbour in $V$ has sum zero, and a repeated edge is reduced by $a_e^2=(q-p)a_e+pq$; a pattern without leaves is treated by expanding the square and using item (4), with $1/p\le N/r$ and, for $p>\frac12$, $(1-p)/(d-r)=p/r$. The final exponent count uses $p/r=1/d$ and $v+1\le e+\chi$. None of these uses the parity of $N$.
\end{proof}

\subsection{The norm bound}
For a $2j$-regular graph $H$ with adjacency matrix $A_H$ let $Y_H$ be the matrix with zero diagonal and $(Y_H)_{xy}=(A_H)_{xy}/p-1$ for $x\ne y$, where $p=j/n$, and put $B_H=Y_H/N$. The row sums of $Y_H$ vanish, $\|B_H\|_{\op}=\|V\|_{\op}/(pN)$ and $pN\ge 2j$.

Fix an ordered $2$-factorization $\Fac$ of $K_N$ and let $\Fac_j$ be the union of a uniformly random set of $j$ of its $n$ colours, a random $2j$-regular graph.

\begin{lemma}\label{lem:norm}
Let $c>0$ and $K$ be fixed. Uniformly for $b/2\le j\le n$,
\[
 \mu_{2j}\bigl(\|B_G\|_{\op}>cj^{-1/3}\bigr)=O(N^{-K}),
\]
and the same bound holds for $\Fac_j$ in place of $G$, uniformly in $\Fac$.
\end{lemma}
\begin{proof}
For $j=n$ we have $B=0$. For $\mu_{2j}$ this is \OF{Lemma~6.2}, which rests on Proposition~\ref{prop:OF}(4) and, besides, only on the facts that a closed walk has at most one more vertex than it has distinct edges and that $Np\le4j$ here; the degree is $2j$, and the parity of $N$ plays no role.

For $\Fac_j$, let $\Pi_c$ be the adjacency matrix of colour $c$; then $\sum_c\Pi_c=\mathbf J-I$ and $\|\Pi_c\|_{\op}=2$. Choose the colours independently with probability $p=j/n$, with indicators $\xi_c$, and let $V'=\sum_c(\xi_c-p)\Pi_c$. In the expansion of $\E\tr V'^{2k}$ a word of colours contributes only if each of its letters occurs at least twice, and then at most $N2^{2k}p^{\sigma}$, where $\sigma\le k$ is the number of distinct letters. There are at most $C_kn^\sigma$ such words. Hence $\E\tr V'^{2k}\le C_k'Nj^k$. Conditioning on exactly $j$ colours costs a factor at most $n+1$, since $j=pn$ is the mode of the binomial law, and on this event $V'=V$. As $\|B\|_{\op}>cj^{-1/3}$ implies $\|V\|_{\op}>2cj^{2/3}$, Markov's inequality gives the bound $O(N^2j^{-k/3})$, and $k$ is arbitrary. (Choosing the colours independently and conditioning on their number is done in the same way in the proof of \cite[Lemma~2.1]{Mira}.)
\end{proof}

\section{A polynomial and its zero-free disc}\label{sec:zerofree}

As in \OF{Section~7}, the method of this section goes back to \cite[Appendix~A]{Mira}: the Gaussian representation, in which a factor $\e^{-w}$ is inserted at each site because the row sums vanish, the tree formula for the cumulants with its proof by random priorities, and the induction on the number of sites. The completion of the square which leads to \eqref{eq:QR} is, up to the parameter $\lambda$, an identity of Divoux and Wang \cite[Lemma~3.5 and proof of Proposition~3.8]{DW}; the tree formula is the interpolation formula of Abdesselam and Rivasseau \cite{AR}. What is different for $2$-factors is the identity with two Gaussian fields, the expansion with units of one or two sites, and the integral over $s$, which takes the place of the Gamma variable used for perfect matchings in \cite{DW}, \cite{Mira} and \cite{OF}.

\subsection{Statement}
Let $H$ be $2j$-regular, $Y=Y_H$ and $B=B_H$ as above, and let $F$ be a uniform $2$-factor of $K_N$. Put
\[
 W_H(t)=\E_F\prod_{e\in F}(1+tY_e),
\]
a polynomial of degree at most $N$ with $W_H(0)=1$. Since $1+Y_e=\ind_{\{e\in H\}}/p$, we have
\begin{equation}\label{eq:W1}
 W_H(1)=\frac{Z(H)}{\pmk\,p^{N}} .
\end{equation}

\begin{lemma}\label{lem:zero}
Let $\eta=10^{-5}$, $j\ge b$, and $\|B_H\|_{\op}\le2j^{-1/3}$. For all large $N$, $W_H$ has no zero in $|t|\le j^\eta$. Consequently, with $L$ fixed such that $\eta(L+1)\ge1200$, and for the branch of the logarithm vanishing at $t=0$,
\begin{equation}\label{eq:finite}
 \log W_H(1)=\sum_{i=1}^L[t^i]\log W_H(t)+O(N^{-4}).
\end{equation}
\end{lemma}
The second statement follows from the first: write $W_H(t)=\prod_k(1-t/t_k)$ over at most $N$ zeros with $|t_k|>R=j^\eta$; then the terms of order $i>L$ of $\log W_H(1)$ add up to at most $N\sum_{i>L}R^{-i}/i=O(NR^{-L-1})$, and $R^{L+1}\ge b^{1200}$. The rest of the section proves the first statement. Below $j$ and $H$ are as in the lemma and $|t|\le j^\eta$; all estimates are uniform in $H$ and $t$.

\subsection{An identity with two Gaussian fields}
For a complex symmetric matrix $\Sigma$, let $\E_\Sigma$ be the Gaussian expectation with covariance $\Sigma$, defined on polynomials by Wick's formula.

Since $\pmk W_H(t)$ is the sum over $2$-factors of $\prod(1+tY_e)$, it is the coefficient of $\prod_vx_v^2$ in $\prod_{u<v}(1+w_{uv}x_ux_v)$, where $w_{uv}=1+tY_{uv}$. Modulo monomials in which some exponent exceeds $2$,
\[
 \prod_{u<v}(1+w_{uv}x_ux_v)\equiv\exp\Bigl(\frac12\Bigl(\sum_vx_v\Bigr)^2-\frac12\sum_vx_v^2+\frac t2x^{\T}Yx-\frac12\sum_{u<v}w_{uv}^2x_u^2x_v^2\Bigr).
\]
Represent the three non-diagonal exponentials as Gaussian expectations (identities of formal power series in $x$): $\e^{\frac12(\sum x)^2}=\E\,\e^{s\sum x}$ with $s$ a standard Gaussian; $\e^{\frac t2x^{\T}Yx}=\E\,\e^{g\cdot x}$ with $g$ of covariance $tY$; and the last one is $\E\,\e^{\sum_v\zeta_vx_v^2}$ with $\zeta$ of zero variances and covariances $-\frac12w_{uv}^2$. Extracting the coefficient of $x_v^2$ at each vertex gives
\begin{equation}\label{eq:threefields}
 \pmk W_H(t)=\E\prod_{v=1}^N\Bigl(\frac{(s+g_v)^2-1}{2}+\zeta_v\Bigr),
\end{equation}
where $s,g,\zeta$ are independent. Let $\hat Q(s)$ be the expectation of the product over $g$ and $\zeta$. It is a polynomial in $s$, even because $g$ and $-g$ have the same law; so $\hat Q(s)=Q(s^2)$ for a polynomial $Q$ of degree at most $N$, and
\begin{equation}\label{eq:Q}
 \pmk W_H(t)=\E\,Q(s^2).
\end{equation}

\emph{The form of $Q(x)$ for large $|x|$.} Let $x=s^2$ be complex with $|x|\ge N/2$ and put
\[
 \Omega=\frac{4x}{(x-1)^2}\,tY,\qquad\lambda=\frac{1+x^{-1}}2,\qquad\Gamma=\Omega(I+\lambda\Omega)^{-1}.
\]
Put $w_v=2sg_v/(x-1)$, a field of covariance $\Omega$, and $\zeta'_v=2\zeta_v/(x-1)$, of covariances $C_{uv}=-2w_{uv}^2/(x-1)^2$ ($u\ne v$), $C_{vv}=0$. A direct computation shows that the factor at $v$ in \eqref{eq:threefields} equals $\frac{x-1}2\bigl(1+w_v+\frac{1-x^{-1}}4w_v^2+\zeta_v'\bigr)$. The row sums of $Y$ vanish, so $\sum_vw_v$ has zero covariance with every $w_u$ and we may insert the factor $\prod_v\e^{-w_v}$. With
\[
 h(w)=\e^{-w+\lambda w^2/2},\qquad u(w)=\Bigl(1+w+\frac{1-x^{-1}}4w^2\Bigr)h(w),
\]
the factor becomes $\frac{x-1}2\,(u(w_v)+\zeta_v'h(w_v))\,\e^{-\lambda w_v^2/2}$. One checks that $u(w)=1+O(w^3)$. Finally $\E_\Omega\bigl[f(w)\e^{-\lambda\sum w_v^2/2}\bigr]=\det(I+\lambda\Omega)^{-1/2}\,\E_\Gamma f(\xi)$ (complete the square for positive $\Omega$ and continue analytically). Hence, for all large $N$ and $|x|\ge N/2$,
\begin{equation}\label{eq:QR}
 Q(x)=\Bigl(\frac{x-1}2\Bigr)^{N}R(x),\qquad R(x)=\det(I+\lambda\Omega)^{-1/2}\,\E_{\Gamma,C}\prod_{v=1}^N\bigl(u(\xi_v)+\zeta'_vh(\xi_v)\bigr),
\end{equation}
where $\xi$, of covariance $\Gamma$, and $\zeta'$ are independent.

\subsection{Cluster expansion}
\begin{lemma}\label{lem:cluster}
For $|x|\ge N/2$ we have $R(x)=\e^{\Phi(x)}$, where $\Phi$ is analytic and $\Phi(x)=o(N)$ uniformly.
\end{lemma}
\begin{proof}
\emph{Covariances.} Here $|4x/(x-1)^2|\le5/|x|$. Hence $\|\Omega\|_{\op}\le10\,|t|\,\|B\|_{\op}\le20j^{\eta-1/3}$, and $\|\Gamma\|_{\op}\le\delta:=40j^{\eta-1/3}$. The absolute row sums of $Y$ are at most $2N$, so those of $\Omega$ are $O(j^\eta)$; expanding $\Gamma$ in powers of $\Omega$, using this for the first $1000$ powers and bounding a row sum by $\sqrt N$ times the norm for the tail, we get $\max_a\sum_c|\Gamma_{ac}|\le j^{1/20}$. Next, $p=j/n$ and $|w_{uv}|$ is at most $1+j^\eta n/j$ on the $2j$ neighbours of $u$ in $H$ and at most $1+j^\eta$ elsewhere, while $|x-1|\ge N/3$. This gives $\max_u\sum_v|C_{uv}|\le\beta:=C_1j^{2\eta-1}$.

\emph{Polymers.} By Wick's formula in $\zeta'$,
\[
 \E\prod_{a\in S}\bigl(u(\xi_a)+\zeta'_ah(\xi_a)\bigr)=\sum_{M}\prod_{ab\in M}C_{ab}\;\E\Bigl[\prod_{ab\in M}h(\xi_a)h(\xi_b)\prod_{a\in S\setminus V(M)}u(\xi_a)\Bigr]=:X(S),
\]
the sum over matchings $M$ on a set $S\subset[N]$. Call \emph{units} the pairs of $M$ and the single sites outside $V(M)$, and expand the last expectation into joint cumulants of the functions attached to the units. Collecting the sites of the units of one cumulant into a set $P$ shows
\[
 X(S)=\sum_{\{P_1,\dots,P_m\}\text{ partition of }S}\prod_iz(P_i),
\]
where $z(P)$ is the sum, over matchings $M$ on $P$, of $\prod_MC_{ab}$ times the joint cumulant of all the units of $(P,M)$. Write $z(P)=\ind_{\{|P|=1\}}+\omega(P)$.

\emph{Forest interpolation.} We recall \OF{(7.6)}. If $\xi$ is centred Gaussian with covariance $\Gamma$ and $g_a$, $a\in S$, are functions, the joint cumulant of the $g_a(\xi_a)$ is
\[
 \sum_{\vartheta}\prod_{ac\in\vartheta}\Gamma_{ac}\int_{[0,1]^{|S|-1}}\E_{\Sigma(\vartheta,r)}\prod_{a\in S}g_a^{(\deg_\vartheta a)}(\xi_a)\dif r ,
\]
the sum over the trees $\vartheta$ on $S$, with one parameter $r_f\in[0,1]$ for each edge $f$ of $\vartheta$, where $\Sigma(\vartheta,r)_{ac}=\Gamma_{ac}\Theta_{ac}$ and $\Theta_{ac}$ is the minimum of the parameters on the path of $\vartheta$ from $a$ to $c$ ($\Theta_{aa}=1$). The same proof gives the version needed here, with units in place of sites (priorities are given only to the Wick pairs joining different units): now $\vartheta$ is a tree on the set of units, each of its edges is given two sites $a$ and $c$ in the two units which it joins and carries $\Gamma_{ac}$, one sums also over these choices, $\Theta_{ac}$ is computed along the path joining the units of $a$ and $c$ and equals $1$ inside a unit, and the function at a site $a$ ($h$ if $a$ is paired, $u$ if not) is differentiated as many times as there are edges of $\vartheta$ at $a$. The matrix $\Theta$ is positive semidefinite with unit diagonal, hence $\|\Sigma(\vartheta,r)\|_{\op}\le\delta$. The chosen edges $ac$ together with the pairs of $M$ form a tree $\tau$ on $P$.

\emph{Bounds.} Let $v=|P|\ge2$ and $m=|M|$, and let $d_a$ be the number of interpolation edges at $a$ (at most its degree in $\tau$). The functions $h$, $u$ are entire with growth $\e^{C|w|^2}$, uniformly in $x$, and $u-1$ vanishes to order three. By Cauchy's estimate, $|h^{(k)}(w)|\le C^{k+1}\sqrt{k!}\,\e^{C|w|^2}$ and, for $k\ge1$, $|u^{(k)}(w)|\le C^{k+1}\sqrt{k!}\,|w|^{\max(3-k,0)}\e^{C|w|^2}$. An unpaired site has $d_a\ge1$ since $v\ge2$. The realisation of the complex Gaussian vector used in \OF{(7.3)} has density at most $3^v$ times that of independent Gaussians of variance $3\delta/2$. Hence the integral is at most $C^v\delta^{e/2}\prod_a\sqrt{\deg_\tau(a)!}$, where $e=\sum_{a\notin V(M)}\max(3-d_a,0)$. The degrees of $\tau$ add up to $2v-2$ and each of the $2m$ paired sites uses one of them for its pair, so
\[
 e\ge3(v-2m)-(2v-2-2m)=v+2-4m .
\]
Now sum over the sets $P$ containing a given site. Place the other sites successively along $\tau$, dropping distinctness: an interpolation edge costs $\sum_c|\Gamma_{ac}|\le j^{1/20}$ and a pair costs $\sum_c|C_{ac}|\le\beta$; divide by $(v-1)!$ for the labelling. There are at most $2^{v}$ choices of the pairs among the edges of a given labelled tree, and by Cayley's formula with prescribed degrees $\sum_\tau\prod\sqrt{\deg_\tau(a)!}\le(v-1)!\,C^v$. The power of $j$ is therefore at most
\[
 \frac{v-1-m}{20}-(1-2\eta)m-\Bigl(\frac16-\frac\eta2\Bigr)\max(v+2-4m,0)\le\frac{v-1}{20}-\Bigl(\frac16-\frac\eta2\Bigr)(v+2)\le-\frac v{10},
\]
since $1-2\eta\ge4(\frac16-\frac\eta2)$. Hence $\sum_{P\ni a,\,|P|=v}|\omega(P)|\le C^vj^{-v/10}$. For $v=1$, $\omega(P)=\E u(\xi_a)-1=O(\delta^{3/2})$.

\emph{Conclusion.} We have $X(S)=X(S\setminus\{a\})+\sum_{a\in P\subset S}\omega(P)X(S\setminus P)$, and $\sum_{P\ni a}|\omega(P)|2^{|P|}=o(1)$. By induction on $|S|$ this gives $X(S)\ne0$, $X(S)/X(S\setminus\{a\})=1+o(1)$ and $|X(S\setminus\{c\})/X(S)|\le2$ for $a,c\in S$. Writing $X([N])$ as a product of these ratios, each analytic in $x$ and close to $1$, we get $\log X([N])=o(N)$ with an analytic branch. Also $\log\det(I+\lambda\Omega)=o(N)$ analytically, as $\|\lambda\Omega\|_{\op}=o(1)$.
\end{proof}

\subsection{The integral over \texorpdfstring{$s$}{s}}
\begin{proof}[Proof of Lemma~\ref{lem:zero}]
By \eqref{eq:Q} it suffices that $\E Q(s^2)\ne0$, where $s^2$ has density $(2\pi x)^{-1/2}\e^{-x/2}$. Substituting $x=2Ny$,
\[
 \E\,Q(s^2)=\sqrt{\frac N\pi}\int_0^\infty Q(2Ny)\,\e^{-Ny}y^{-1/2}\dif y .
\]
For $|y-1|\le\frac12$, and more generally for $|y|\ge\frac14$, \eqref{eq:QR} and Lemma~\ref{lem:cluster} give $Q(2Ny)=N^Ny^N\e^{\Phi_1(y)}$, where $\Phi_1(y)=N\log(1-\frac1{2Ny})+\Phi(2Ny)$ is analytic and $o(N)$.

\emph{Saddle point.} Let $\psi(y)=\log y-y+\Phi_1(y)/N$. By Cauchy's estimate $\Phi_1/N$ and its derivatives are $o(1)$ on $|y-1|\le\frac13$. Hence $\psi$ has a critical point $y_*=1+o(1)$, with $\psi''(y_*)=-1+o(1)$. Move the segment $[\frac34,\frac54]$ to $y_*+[-\frac14,\frac14]$, adding two short connecting pieces. On the new segment $\Re(\psi(y_*+\tau)-\psi(y_*))\le-\tau^2/4$, so Laplace's method gives
\[
 \int_{y_*+[-1/4,1/4]}\e^{N\psi(y)}y^{-1/2}\dif y=(1+o(1))\sqrt{2\pi/N}\;\e^{N\psi(y_*)}\ne0,
\]
of modulus $\e^{-N+o(N)}$.

\emph{The rest.} On the connecting pieces and on the real points $y\ge\frac14$ outside $[\frac34,\frac54]$, $\Re \psi(y)$ is at most $\max(\log y-y)+o(1)$ with $\log\frac54-\frac54<-1.02$ and $\log\frac34-\frac34<-1.02$; the integral over $[\frac54,\infty)$ converges with the same exponential rate. Their total is $\e^{-1.02N+o(N)}$. There remains $0\le x\le N/2$. There we use that $Q$ is a polynomial: by the maximum principle and \eqref{eq:QR}, $|Q(x)|\le\max_{|x|=N/2}|Q|\le(N/4)^N\e^{o(N)}$. Since $\log4>1$, this part is also negligible compared with $N^N\e^{-N+o(N)}$. Hence $\E Q(s^2)\ne0$.
\end{proof}

\section{Shape of the Taylor coefficients}\label{sec:shape}

\subsection{Number of 2-factors containing a given graph}
Let $S$ be a set of $k$ edges of $K_N$ of maximum degree at most $2$. Let $p_1$ be the number of its components which are single edges, $p_2$ the number of its other paths, and $p_S=p_1+p_2$. The number of vertices met by $S$ is $k+p_S$.

\begin{lemma}\label{lem:egf}
With $[x^m]$ denoting a coefficient,
\[
 \#\{F\supset S\}=(N-k-p_S)!\,[x^{N-k-p_S}]\,\e^{-\frac x2-\frac{x^2}4}\sum_{i=0}^{p_1}\binom{p_1}i(-1)^{p_1-i}\,(2(i+p_2)-1)!!\,(1-x)^{-(i+p_2)-\frac12}.
\]
\end{lemma}
\begin{proof}
The cycles of $S$ are complete already. A $2$-factor containing $S$ amounts to a partition into cycles of the free vertices (variable $x$), the single edges (variables $y_i$) and the other paths (variables $z_i$), each path having two orientations. The exponential generating function of cycles is $-\frac12\log(1-x-2\sum y_i-2\sum z_i)$. Exactly the following must be removed from it: a single free vertex ($x/2$), a cycle of two free vertices ($x^2/4$), and a single edge closed on itself ($y_i$). Exponentiate and take the coefficient of $y_1\cdots y_{p_1}z_1\cdots z_{p_2}$ by differentiating once in each of these variables; $i$ counts the derivatives in the $y$'s which fall on the power.
\end{proof}

\begin{lemma}\label{lem:qN}
Let $q_N(k,p_1,p_2)=2^{-p_S}N^k\,\PP(S\subset F)$, where $F$ is a uniform $2$-factor of $K_N$. For bounded $k,p_1,p_2$ and every fixed $M$,
\[
 \log q_N=\sum_{\nu=1}^{M}N^{-\nu}P_\nu(k,p_1,p_2)+O(N^{-M-1}),
\]
where $P_\nu$ is a polynomial of degree at most $\nu+1$ without constant term, and $P_1=\frac12(k^2+p_1+2p_2)$.
\end{lemma}
\begin{proof}
Put $E_i=[x^i]\e^{-x/2-x^2/4}$, which decays faster than geometrically, with $\sum_iE_i=\e^{-3/4}$. Expanding $(1-x)^{-m-1/2}$ in Lemma~\ref{lem:egf} (the factor $(2m-1)!!$ cancels), writing $\delta=p_1-i$, and dividing by the same formula for $S=\varnothing$, one finds
\[
 q_N=\prod_{i=1}^k\Bigl(1-\frac{2i-1}{2N}\Bigr)^{-1}\cdot\frac{\sum_{a\ge0}E_a\prod_{r<a}\bigl(1-\frac{k+p_S+r}N\bigr)\sum_{\delta}\binom{p_1}\delta\bigl(-\frac1{2N}\bigr)^{\delta}\prod_{i=1}^{a+\delta}\bigl(1-\frac{2k+2i-1}{2N}\bigr)^{-1}}{\sum_{a\ge0}E_a\prod_{r<a}\bigl(1-\frac rN\bigr)\prod_{i=1}^{a}\bigl(1-\frac{2i-1}{2N}\bigr)^{-1}} .
\]
The sums over $a$ stop where the first product vanishes, and the terms grow at most like $2^a|E_a|$, so they may be expanded in $1/N$ term by term. The logarithm of the first product has coefficient $\frac1{\nu2^\nu}\sum_{i\le k}(2i-1)^\nu$ at $N^{-\nu}$, a polynomial in $k$ of degree $\nu+1$. In the quotient, each power of $1/N$ brings at most one degree in $(k,p_1,p_2)$ (the factor $\binom{p_1}\delta$ comes with $N^{-\delta}$), and the quotient equals $1$ when $k=p_1=p_2=0$. So its logarithm has coefficients of degree at most $\nu$. The formula for $P_1$ follows by inspection: the first product gives $k^2/(2N)$, and the terms of order $1/N$ in the quotient give $(p_1+2p_2)/(2N)$.
\end{proof}

\subsection{Cumulants}
\begin{lemma}\label{lem:hyper}
Let $\rho$ and $\chi$ be fixed integers, and let $q_N$ be positive functions of $\kappa\in\mathbb Z_{\ge0}^\rho$ such that, uniformly for bounded $\kappa$,
\begin{equation}\label{eq:qhyp}
 \log q_N(\kappa)=\sum_{\nu=1}^{\chi}N^{-\nu}P_\nu(\kappa)+O(N^{-\chi}),
\end{equation}
where $P_\nu$ is a polynomial not depending on $N$, of degree at most $\nu+1$ and without constant term. Let $f(U)=q_N\bigl(\sum_{s\in U}\kappa_s\bigr)$ for $U\subset[\chi]$, with bounded $\kappa_s\in\mathbb Z_{\ge0}^\rho$. Then
\[
 \sum_{\pi\text{ partition of }[\chi]}(-1)^{|\pi|-1}(|\pi|-1)!\prod_{B\in\pi}f(B)=O(N^{1-\chi}).
\]
\end{lemma}
\noindent By Lemma~\ref{lem:qN}, the hypothesis holds with $\rho=3$ and $\kappa=(k,p_1,p_2)$ for the function $q_N$ defined there, where $q_N$ is extended to all triples $(k,p_1,p_2)$ by the formula in the proof of Lemma~\ref{lem:qN}.
\begin{proof}
We may assume $\chi\ge2$. Expand each $P_\nu(\sum_{s\in U}\kappa_s)$ into monomials and group them by the set $V\subset U$ of indices $s$ which they involve; a monomial of $P_\nu$ involves at most $\nu+1$ indices. So $\log f(U)=\sum_{\emptyset\ne V\subset U}\psi(V)+O(N^{-\chi})$, where $\psi(V)$ does not depend on $U$ and $\psi(V)=O(N^{-\max(1,|V|-1)})$. Put $t_V=\e^{\psi(V)}-1$. Up to $O(N^{-\chi})$, $\prod_{B\in\pi}f(B)$ is the sum of $\prod_{V\in\mathcal V}t_V$ over the families $\mathcal V$ of sets each contained in a block of $\pi$. In the alternating sum, the M\"obius inversion over partitions keeps exactly the families which form a connected hypergraph on $[\chi]$. Such a family has $\sum_{V\in\mathcal V}(|V|-1)\ge\chi-1$, hence $\prod t_V=O(N^{1-\chi})$.
\end{proof}

\subsection{The coefficients}
In this subsection $\homm(F,B)$ is the sum over all maps $\varphi\colon V(F)\to[N]$ of $\prod_{uv\in F}B_{\varphi(u)\varphi(v)}$, for a multigraph $F$.

\begin{lemma}\label{lem:templates}
For fixed $i$, $[t^i]\log W_H(t)$ is a fixed finite linear combination of quantities $\homm(F,B)$, where $F$ has $i$ edges and each of its components has minimum degree at least two. The scalar in front of a term with $\chi$ components is $O_i(N^{1-\chi})$ and does not depend on $H$.
\end{lemma}
\begin{proof}
By definition and Lemma~\ref{lem:qN},
\[
 W_H(t)=\sum_{S}2^{p_S}\,q_N(S)\,t^{|S|}\prod_{e\in S}B_e,
\]
the sum over graphs $S$ of maximum degree at most two; their components are paths and cycles. The sum over $S$ is a sum over injective placements of the vertices of a disjoint union of such shapes. Remove injectivity by M\"obius inversion on the partitions $\rho$ of the vertex set (multiplier $\prod_{U\in\rho}(-1)^{|U|-1}(|U|-1)!$, summation over all maps of the quotient). Group the shapes according to the connected components of the quotient, and call such a group, with its identifications, a \emph{cluster} $\gamma$; its quotient is a connected multigraph $F_\gamma$. The weight is then a product over clusters, $a(\gamma)=c_\gamma t^{|\gamma|}\homm(F_\gamma,B)$ with constants $c_\gamma$ independent of $N$, except for $q_N$, which depends on the sum of the parameters $(k,p_1,p_2)$ of all clusters. Thus
\[
 W_H(t)=\sum_{\chi\ge0}\frac1{\chi!}\sum_{\gamma_1,\dots,\gamma_\chi}f(\{1,\dots,\chi\})\prod_sa(\gamma_s),
\]
where $f(U)=q_N$ at the sum of the parameters of $\gamma_s$, $s\in U$. By the exponential formula (as formal power series in $t$, up to a given order), $\log W_H$ is the same expression with $f$ replaced by its cumulant (the alternating sum of Lemma~\ref{lem:hyper}) and $\chi\ge1$. Apply Lemma~\ref{lem:hyper}. A loop gives zero because $B_{xx}=0$, and a vertex of degree one gives zero because the row sums of $B$ vanish.
\end{proof}

\subsection{Reduction to subgraph counts}
Let $L$ be the fixed integer of Lemma~\ref{lem:zero} and $\Lambda_H=\sum_{i=1}^L[t^i]\log W_H(t)$.

\begin{lemma}\label{lem:shape}
There are finitely many simple graphs $F_i$, $i\in\mathcal I$, not depending on $N$ or $j$, each with a cycle, such that for every $2j$-regular graph $H$
\[
 \Lambda_H=c_0+\sum_{i\in\mathcal I}c_i\inj(F_i,H),
\]
where $c_0,c_i$ depend only on $N,j$. If $F_i$ has $v$ vertices, $e$ edges and $\chi$ components (isolated vertices included), then
\begin{equation}\label{eq:tpl}
 |c_i|\le CN^{1-\chi}j^{-e}\qquad\text{and}\qquad v+1\le e+\chi .
\end{equation}
\end{lemma}
\begin{proof}
This is the argument of \OF{Lemma~7.6}; the reduction of forest counts to constants is as in \cite[Section~2.2]{Mira}, and expressing $\log Z$ by finitely many connected counts is also the purpose of \cite[Appendix~A]{Mira}. In each $\homm(F,B)$ of Lemma~\ref{lem:templates}, $F$ having $\chi_0$ components, write for distinct ends $B_{uv}=\frac{d}{2Nj}(A_H)_{uv}-\frac1N$. Expand, and split according to which vertices of $F$ have equal images. One gets counts $\inj(F',H)$, where $F'$ consists of the edges which received $A_H$, after identification of equal vertices and suppression of repeated edges. If $\mu$ edges received the constant and $m$ edges the matrix $A_H$, the coefficient is $O(N^{1-\chi_0-\mu}j^{-m})$, while $\chi\le\chi_0+\mu$ and $e\le m$; so it is $O(N^{1-\chi}j^{-e})$. If $F'$ is a forest, $\inj(F',H)$ equals $N^\chi(2j)^e$, the same for all $2j$-regular $H$, minus the injective counts of the proper quotients of $F'$, which have fewer vertices, no more components and no more edges. By induction on the number of vertices we may assume that $F'$ has a cycle, the constants going into $c_0$. Then $v-e\le\chi-1$.
\end{proof}

\section{Concentration of the number of 2-factors}\label{sec:concentration}

The proof of the next proposition is that of \OF{Section~9}, with $2$-factors in the place of perfect matchings. For perfect matchings of bipartite regular graphs, the fact that the mean deviations have a small sum over the degrees is \cite[Proposition~B.1]{Mira}, with a different proof. Viewing a graph as a sparser graph plus one factor, as we do for sparse degrees, also occurs in \cite[Appendix~B]{Mira}.

\begin{proposition}\label{prop:conc}
Uniformly for $b\le j\le n$,
\begin{equation}\label{eq:conc}
 \E_{2j}\Bigl|\frac Z{z_{2j}}-1\Bigr|\le C\bigl(j^{-3/2}+N^{-2}\bigr).
\end{equation}
Moreover, for $4j\ge n$,
\begin{equation}\label{eq:densez}
 \E_{2j}\Bigl(\frac Z{z_{2j}}-1\Bigr)^2\le CN^{-3},\qquad\log z_{2j}=\log(\pmk p^N)+\E_{2j}\Lambda_G+O(N^{-3}),
\end{equation}
where $p=j/n$.
\end{proposition}

By Lemma~\ref{lem:shape} and Proposition~\ref{prop:OF}(6), $\Var_{\mu_{2j}}\Lambda_G\le Cj^{-3}$ for $j<n$ (and it is $0$ for $j=n$). Put $\bar\Lambda_j=\E_{2j}\Lambda_G$ and $\Delta=\Lambda_G-\bar\Lambda_j$.

\subsection{Dense degrees: \texorpdfstring{$4j\ge n$}{4j >= n}}
Now $p\ge\frac14$, so $|B_{uv}|\le C/N$. Each component of a multigraph in Lemma~\ref{lem:templates} has at least as many edges as vertices, hence $\Lambda_G$ is bounded on \emph{all} $2j$-regular graphs. Let $\Upsilon=Z/(\pmk p^N\e^{\bar\Lambda_j})=W_G(1)\e^{-\bar\Lambda_j}$. Call $G$ good if $\|B_G\|_{\op}\le j^{-1/3}$. For good $G$, Lemma~\ref{lem:zero} gives $\Upsilon=\exp(\Delta+O(N^{-4}))$, so that $|\Upsilon-1-\Delta|\le C(\Delta^2+N^{-4})$ and $|\Upsilon-1|\le C(|\Delta|+N^{-4})$. A graph which is not good has $\|V\|_{\op}>j^{2/3}$, an event of probability at most $\exp(-cN^{4/3})$ by Proposition~\ref{prop:OF}(3), while $\Upsilon\le\e^{CN}$ always, as $Z\le\pmk$. Since $\E_{2j}\Delta=0$ and $\E_{2j}\Delta^2\le CN^{-3}$, we get $\E_{2j}\Upsilon=1+O(N^{-3})$ and $\E_{2j}(\Upsilon-1)^2=O(N^{-3})$. As $Z/z_{2j}=\Upsilon/\E_{2j}\Upsilon$, this proves \eqref{eq:densez}, and \eqref{eq:conc} for $4j\ge n$.

\subsection{Sparse degrees: \texorpdfstring{$b\le j<n/4$}{b <= j < n/4}}
Let $\alpha_j=z_{2j}/(\pmk p^N\e^{\bar\Lambda_j})$ and $\zeta=Z/z_{2j}$, and call $G$ good if $\|B_G\|_{\op}\le j^{-1/3}$. Since $\E_{2j}\zeta=1$, $\E_{2j}|\zeta-1|=2\E_{2j}(1-\zeta)^+$; on good graphs $\log\zeta=\Delta-\log\alpha_j+O(N^{-4})$, and $(1-\zeta)^+\le\min(1,(-\log\zeta)^+)$. Hence
\[
 \E_{2j}|\zeta-1|\le2\bigl((\Var_{\mu_{2j}}\Lambda_G)^{1/2}+\max(\log\alpha_j,0)+CN^{-4}+\mu_{2j}(G\text{ not good})\bigr),
\]
and by Lemma~\ref{lem:norm} it remains to prove
\begin{equation}\label{eq:alpha}
 \log\alpha_j\le C(j^{-3/2}+N^{-2}).
\end{equation}

\emph{Exceptional graphs.} Call $G$ exceptional if $\|B_G\|_{\op}>2j^{-1/3}$ or $|\Delta|>1$, and let $\nu=\E_{2j}[Z\ind_{\{G\text{ exceptional}\}}]/z_{2j}$. On the other graphs, by Lemma~\ref{lem:zero},
\[
 Z=\pmk p^NW_G(1)\le\pmk p^N\e^{\bar\Lambda_j+CN^{-4}}(1+\Delta+\Delta^2).
\]
The last factor is positive for every $\Delta$, so we may average over all graphs: $(1-\nu)z_{2j}\le\pmk p^N\e^{\bar\Lambda_j+CN^{-4}}(1+\Var_{\mu_{2j}}\Lambda_G)$. Hence, when $\nu\le\frac12$, $\log\alpha_j\le\Var_{\mu_{2j}}\Lambda_G+2\nu+CN^{-4}$. Since the variance is at most $Cj^{-3}$, \eqref{eq:alpha} follows once $\nu\le C(j^{-3/2}+N^{-2})$, a bound which in particular gives $\nu\le\frac12$.

\emph{Seeing $G$ through a 2-factor which it contains.} The map $(G,F)\mapsto(G'=G\setminus F,F)$ is a bijection from the pairs ($G$ of degree $2j$, $F$ a $2$-factor of $G$) to the pairs ($G'$ of degree $2j-2$, $F$ a $2$-factor of the complement $\bar G'$). Let $r(G')$ be the proportion of $2$-factors $F$ of $\bar G'$ for which $G'\cup F$ is exceptional. The graph $\bar G'$ is uniform of degree $D=2n-2j+2\ge 3N/4$, and \eqref{eq:densez} applies to the degree $D$. By the Cauchy--Schwarz inequality and $0\le r\le1$,
\[
 \nu=\frac{\E_{2j-2}[Z(\bar G')\,r(G')]}{\E_{2j-2}Z(\bar G')}\le\Bigl(\frac{\E_{D}Z^2}{z_D^2}\Bigr)^{1/2}\bigl(\E_{2j-2}r^2\bigr)^{1/2}\le\bigl(2\,\E_{2j-2}r\bigr)^{1/2}.
\]
It remains to show $\E_{2j-2}r\le C(N^{-4}+j^{-3})$.

\emph{When is $G=G'\cup F$ exceptional?}
(i) \emph{Norm.} Let $Y'=Y_{G'}$ and let $\Pi$ be the adjacency matrix of $F$. Then $Y_G=(1-1/j)Y'-(\mathbf J-I)/j+\Pi/p$ with $p=j/n$. Since $\|\Pi\|_{\op}\le2$, if $\|Y'/N\|_{\op}\le(j-1)^{-1/3}$ then $\|Y_G/N\|_{\op}\le(1-1/j)(j-1)^{-1/3}+2/j\le2j^{-1/3}$. So the norm of $G$ can be large only if $G'$ violates $\|Y'/N\|_{\op}\le(j-1)^{-1/3}$, which has probability $O(N^{-4})$ by Lemma~\ref{lem:norm} (applied at $j-1\ge b/2$).

(ii) \emph{Counts.} We have $\inj(F_i,G)=\inj(F_i,G')+\mathrm{new}_i$, where $\mathrm{new}_i$ counts the embeddings of $F_i$ into $G$ which use an edge of $F$. Hence $\Delta=\Delta'(G')+\varsigma+\sum_ic_i\,\mathrm{new}_i$, with the $c_i$ of degree $2j$,
\[
 \Delta'(G')=\sum_ic_i\bigl(\inj(F_i,G')-\E_{2j-2}\inj(F_i,\cdot)\bigr),\qquad\varsigma=\sum_ic_i(\E_{2j-2}-\E_{2j})\inj(F_i,\cdot).
\]
By Proposition~\ref{prop:OF}(5) the two means of $\inj(F,\cdot)$, for a graph with $v$ vertices and $e$ edges, differ by $O(N^vp^e/j)$; with \eqref{eq:tpl} this gives $\varsigma=O(1/j)$. So $|\Delta|>1$ forces $|\Delta'|>\frac13$ or $|c_i|\,\mathrm{new}_i>1/(3|\mathcal I|)$ for some $i$.

(iii) Consequently, writing $\E_F$ for the mean over the $2$-factors of $\bar G'$,
\[
 r(G')\le\ind_{\{\|Y'/N\|_{\op}>(j-1)^{-1/3}\}}+9\Delta'^2+\sum_i(3|\mathcal I|c_i)^4\,\E_F\,\mathrm{new}_i^4 .
\]
The $c_i$ of degree $2j$ satisfy the hypothesis of Proposition~\ref{prop:OF}(6) at degree $2j-2$ too, so $\E_{2j-2}\Delta'^2\le Cj^{-3}$. Since $|c_i|\le CN^{1-\chi}j^{-e}$, the next lemma bounds the last terms by $Cj^{-4}$, which completes the proof of Proposition~\ref{prop:conc}.

\begin{lemma}\label{lem:new}
Let $F_0$ be one of the graphs $F_i$, with $v$ vertices, $e$ edges and $\chi$ components, and $b\le j<n/4$. Then $\E_{2j-2}\E_F\,\mathrm{new}^4\le Cj^{4(e-1)}N^{4(\chi-1)}$.
\end{lemma}
\begin{proof}
Expand $\mathrm{new}^4$ over four embeddings $\varphi_1,\dots,\varphi_4$ and let $F^\cup=\bigcup\varphi_tF_0$. In a nonzero term the set $S=F^\cup\cap F$ meets every $\varphi_tF_0$, and $F^\cup\setminus S\subset G'$. There are boundedly many possible sets $S$, and by Lemma~\ref{lem:matchprob} (for $\bar G'$, of degree at least $3N/4$) and Proposition~\ref{prop:OF}(2),
\[
 \E\,\ind_{\{S\subset F,\ F^\cup\setminus S\subset G'\}}\le CN^{-|S|}(j/N)^{|F^\cup|-|S|}=Cj^{|F^\cup\setminus S|}N^{-|F^\cup|},
\]
with $|F^\cup\setminus S|\le4(e-1)$. Finally, since $v+1\le e+\chi$, for every bounded set $R$ of edges $\sum_\varphi N^{-|\varphi F_0\setminus R|}\le CN^{\chi-1}$ by \OF{(9.4)} (a counting of embeddings in which the parity of $N$ plays no role). Applying this to one embedding after the other gives $\sum N^{-|F^\cup|}\le CN^{4(\chi-1)}$.
\end{proof}

\section{The small block}\label{sec:block}

\begin{proposition}\label{prop:block}
Uniformly along $k\to\infty$ with $k\le 2b$, $\E_{2k}(f_k-1)^2=o(1)$.
\end{proposition}

By \eqref{eq:ck}, $\E_{2k}f_k=C_k/(\Nr_{2k}P_k)\to1$, so only an upper bound for $\E_{2k}f_k^2$ is needed. It counts pairs of $2$-factorizations of one graph.

\subsection{Profiles and cells}
Let $(F_i)$ and $(F'_j)$ be two ordered $2$-factorizations of a $2k$-regular graph $G$. The \emph{cells} $F_i\cap F'_j$ partition the edges of $G$. Let $a_{ij}(v)\in\{0,1,2\}$ be the degree of $v$ in the cell $(i,j)$. The matrix $A(v)=(a_{ij}(v))$ has all row and column sums equal to $2$. For a cell $c=(i,j)$ put $M_c=\sum_va_c(v)$ and $n_2(c)=\#\{v:a_c(v)=2\}$.

Fix a \emph{profile} $(A(v))_{v\in[N]}$. Attach to $v$ in cell $c$ a set of $a_c(v)$ labelled half-edges, and choose independent uniform perfect matchings $\nu_c$ of the $M_c$ half-edges of each cell. Let $\mathcal S$ be the event that the result has no loop, no double edge inside a cell and no edge in two cells. Every family of edge-disjoint simple cells with these degrees arises from exactly $\prod_{v,c}a_c(v)!$ choices of matchings. Hence
\begin{equation}\label{eq:sumsq}
 \sum_G\Col(G)^2=\sum_{(A(v))}w(A)\,\PP(\mathcal S\mid A),\qquad w(A)=\prod_{v,c}\frac1{a_c(v)!}\prod_c(M_c-1)!!
\end{equation}
($w(A)=0$ if some $M_c$ is odd). If $X=(X_{ij})$ has independent standard Gaussian entries and
\[
 \Phi(X)=\sum_{A}\prod_c\frac{X_c^{a_c}}{a_c!}=2^{-2k}\per(X\otimes J_2),
\]
the sum over the matrices $A$ as above and $J_2$ the $2\times2$ all-ones matrix, then
\begin{equation}\label{eq:Ik}
 I_k:=\E\,\Phi(X)^N=\sum_{(A(v))}w(A).
\end{equation}

\subsection{The probability of simplicity}
\begin{lemma}\label{lem:cells}
Let $k\to\infty$, $k\le2b$, and let the profile satisfy, with relative errors $o(k^{-2})$, for every cell and all $i\ne i'$, $l\ne l'$: $M_c=2N/k$, $n_2(c)=\frac{N}{k(2k-1)}$,
\[
 \sum_va_{il}a_{il'}(v)=\sum_va_{il}a_{i'l}(v)=\frac{4N}{k(2k-1)},\qquad\sum_va_{il}a_{i'l'}(v)=\frac{8N}{k(2k-1)},
\]
and $M_c$ even. Then
\[
 \PP(\mathcal S\mid A)=\exp\Bigl(-k^2+\frac k4+\frac1{16}+o(1)\Bigr).
\]
\end{lemma}
\begin{proof}
Write $M$ for the order of the $M_c$. We exclude the bad events in three steps.

\emph{Loops.} In each cell the $n_2(c)$ pairs of half-edges at one vertex form a matching, so by \OF{(3.1)} the cell has no loop with probability $\exp(-n_2/M_c+O(n_2/M_c^2))$; the cells are independent. Since $n_2/M_c=\frac1{2(2k-1)}(1+o(k^{-2}))$, the total is $\exp\{-\frac k4-\frac18+o(1)\}$.

\emph{Edges in two cells.} An \emph{atom} consists of two cells $c,c'$, two vertices $u\ne v$, and a pair of half-edges $h$ of $u,v$ in $c$ and $h'$ in $c'$; it occurs if $h\in\nu_c$ and $h'\in\nu_{c'}$. Exclude the atoms one at a time, and let $\mathcal R$ be the event that there is no loop and that the atoms treated before do not occur. Given all matchings but one, say $\nu_{c'}$, the conditional law of $\nu_{c'}$ given $\mathcal R$ is that of a uniform matching avoiding a graph on the half-edges of $c'$. This graph has degree at most $4k+1$: besides the loop, a half-edge at $u$ can only be forbidden to go to the at most two half-edges of a vertex joined to $u$ in another cell, and $u$ has at most $2k$ neighbours. By \OF{Lemma~3.1}, an edge is then chosen with probability at most $(1+O(k/M))/M_{c'}$, and exactly $(1+O(k/M))/M_{c'}$ if it is not forbidden. The same pair $uv$ is forbidden for $h'$ only if $u,v$ are joined in another cell, through one of at most $4k$ pairs of half-edges, each of probability $O(1/M)$: an event of probability $O(k/M)$. Hence $\PP(h'\in\nu_{c'}\mid\mathcal R)=(1+O(k/M))/M_{c'}$. Condition also on $h'\in\nu_{c'}$. The atom being treated is not yet excluded, so $h$ is forbidden in $\nu_c$ only through a third matching, or through a second edge $uv$ of $\nu_{c'}$. The first case has probability $O(k/M)$ as above; a second edge $uv$ has probability $O(1/M)$, by \OF{Lemma~3.1} applied to the remaining $M_{c'}-2$ half-edges. Hence the atom has conditional probability $(1+O(k/M))/(M_cM_{c'})$. Summing over the atoms gives
\[
 \sum_{c<c'}\frac{(\sum_va_ca_{c'})^2-\sum_va_c^2a_{c'}^2}{2M_cM_{c'}}\bigl(1+O(k/M)\bigr)=\sum_{c<c'}\frac{(\sum_va_ca_{c'})^2}{2M_cM_{c'}}+o(1).
\]
The $k^2(k-1)$ pairs of cells in a common row or column contribute $k^2(k-1)\cdot\frac{2}{(2k-1)^2}=\frac k2+o(1)$. The $k^2(k-1)^2/2$ other pairs contribute $\frac{4k^2(k-1)^2}{(2k-1)^2}=k^2-k-\frac14+o(1)$. As every atom is small, the probability that none occurs is $\exp\{-(k^2-\frac k2-\frac14)+o(1)\}$.

\emph{Double edges.} Let $\mathcal R_2$ be the event that there is no loop and no edge in two cells, and treat the cells one after the other. Let $X_c$ count the double edges of cell $c$. Given $\mathcal R_2$, $X_{c''}=0$ for the earlier cells, and all other matchings, $\nu_c$ is a uniform matching avoiding a graph $L_c$ of degree at most $4k+1$. There are $2\binom{n_2(c)}2$ possible double edges (two vertices with two half-edges in $c$, joined in one of two ways). By \OF{Lemma~3.1} applied twice, each has probability $(1+O(k/M))M_c^{-2}$ if neither of its edges lies in $L_c$, and at most that otherwise; the latter happens with probability $O(k/M)$ over the other matchings (for an earlier cell, the condition $X_{c''}=0$ changes upper bounds by a factor $1+o(1)$ only). Hence $\E X_c=\lambda_c(1+O(k/M))$ with $\lambda_c=n_2(c)^2/M_c^2=O(k^{-2})$, and $\E X_c(X_c-1)=O(\lambda_c^2)$, since two double edges with a common vertex exclude each other. By Bonferroni's inequalities $\PP(X_c=0)=1-\lambda_c+O(\lambda_c^2+\lambda_ck/M)$. Multiplying over the $k^2$ cells gives $\exp\{-\sum_c\lambda_c+o(1)\}=\exp\{-\frac1{16}+o(1)\}$.

The three steps add up to the exponent $-k^2+\frac k4+\frac1{16}+o(1)$.
\end{proof}

\subsection{The Gaussian integral}
\begin{lemma}\label{lem:gauss}
Uniformly for $3\le k\le2b$,
\begin{equation}\label{eq:laplace}
 I_k\sim\Bigl(\frac{(2k)!}{2^{2k}}\Bigr)^{N}\Bigl(\frac{2N}{\e k}\Bigr)^{Nk}2^{k-\frac12}\Bigl(\frac{2k-2}{2k-1}\Bigr)^{-(k-1)^2/2}.
\end{equation}
Moreover the profiles which do not satisfy the estimates of Lemma~\ref{lem:cells} with relative errors $O(N^{-1/10})$ carry at most a proportion $\exp(-N^{1/10})$ of $I_k$.
\end{lemma}
\begin{proof}
Put $K=2k$, $G(y)=\log(|\per y|/K!)-(\|y\|^2-K^2)/(2K)$ for a $K\times K$ matrix $y$ (Frobenius norm), and $F(x)=G(x\otimes J_2)$. Substituting $X=\sqrt{2N/k}\,x$ in \eqref{eq:Ik} gives
\[
 I_k=\Bigl(\frac{(2k)!}{2^{2k}}\Bigr)^{N}\Bigl(\frac{2N}{\e k}\Bigr)^{Nk}\Bigl(\frac{N}{\pi k}\Bigr)^{k^2/2}\int_{\mathbb R^{k\times k}}\e^{NF(x)}\,\mathrm{sgn}\bigl(\Phi(x)^N\bigr)\dif x .
\]
Let $\mathbf J$ denote an all-ones matrix, $\rho=N^{-2/5}$. The arguments in the proof of \OF{Lemma~4.4} give the following for matrices of size $K$. They are written there for $K\le2b$ and a ball of radius $\rho$; for $K\le4b$ and radius $2\rho$ the conditions on the range which they use, namely $NK^{3/2}\rho^3=o(1)$, $\sqrt K\rho=o(1)$, $K^3/N=o(\rho^2)$ and $k^2\log N=o(N\rho^2/k)$, all still hold.
\begin{enumerate}
\item[(a)] For $\|y-\mathbf J\|\le2\rho$: $G(y)=\frac12\dif^2G(\mathbf J)[y-\mathbf J]+O(K^{3/2}\|y-\mathbf J\|^3)$, and $-\dif^2G(\mathbf J)$ has eigenvalue $2/K$ on the matrices $(\alpha_i+\beta_j)$ and $(K-2)/(K(K-1))$ on their orthogonal complement.
\item[(b)] For $y\ge0$ with $\|y-\mathbf J\|>2\rho$: $G(y)\le-\rho^2/(2K)$.
\item[(c)] If $\||y|-\mathbf J\|\le2\rho$ and the matrix of signs of $y$ is not of the form $(\alpha_i\beta_j)$, then $|\per y|\le(1-(2-o(1))/(K(K-1)))\per|y|$.
\end{enumerate}
For $y=x\otimes J_2$ we have $\|y-\mathbf J\|=2\|x-\mathbf J\|$, and the signs of $y$ have the product form exactly if those of $x$ do.

\emph{Negligible regions.} Call $x$ good if $\||x|-\mathbf J\|\le\rho$ and its signs have the product form; there are $2^{2k-1}$ such patterns, and they do not change $\Phi$, because the row and column sums of $A$ are even. If $x$ is not good, then $F(x)\le-\rho^2/(4k)$ by (b) and (c). For $\|x\|\le4k$ volume and normalisation cost $\exp(O(k^2\log N))$, which is beaten by $N\rho^2/(4k)$. For $\|x\|>4k$, \OF{Lemma~4.3} applied to $|x|\otimes J_2$ gives $F(x)\le2k\log c-k(c^2-1)\le-\|x\|^2/(2k)$ with $c=\|x\|/k$, and the Gaussian tail is negligible.

\emph{The good regions.} On $\||x|-\mathbf J\|\le\rho$ we have $\|(x-\mathbf J)\otimes J_2\|=2\|x-\mathbf J\|$, and $(u_i+v_l)\otimes J_2$ is again of the additive form, while a matrix orthogonal to these has its tensor product orthogonal to the additive matrices. So by (a), $-\dif^2F(\mathbf J)$ has eigenvalue $4/k$ on a space of dimension $2k-1$ and $\frac4k\cdot\frac{k-1}{2k-1}$ on its complement of dimension $(k-1)^2$. The Taylor error is $o(1)$ after multiplication by $N$, and the Gaussian mass outside the ball is negligible. With the factor $(N/(\pi k))^{k^2/2}$, one region contributes $2^{-(2k-1)/2}\bigl(\frac{2k-2}{2k-1}\bigr)^{-(k-1)^2/2}$ asymptotically. Multiply by $2^{2k-1}$.

\emph{Typical profiles.} The terms of \eqref{eq:Ik} are nonnegative, and the sum over a set of bad profiles is at most the expectation of the corresponding sum with $|X|$. Where $|x|$ lies in the ball this is $\Phi(|x|)^N$ times the probability of the bad event when the $A(v)$ are independent with weights proportional to $\prod|x_c|^{a_c}/a_c!$. These weights are those of the uniform case up to factors $1+O(\sqrt k\,\rho)$. In the uniform case $A$ is the matrix of block transitions of a random permutation of $[2k]$, whence $\E a_c=2/k$, $\PP(a_c=2)=\frac1{k(2k-1)}$, $\E a_{il}a_{il'}=\frac4{k(2k-1)}$ and $\E a_{il}a_{i'l'}=\frac8{k(2k-1)}$. Chernoff's and Hoeffding's inequalities and a union bound give the claim: with $|X|$ all $2^{k^2}$ choices of signs contribute, against $2^{2k-1}$ in $I_k$, and the Chernoff bound absorbs the factor $2^{(k-1)^2}$; outside the ball the integral is negligible as above.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:block}]
By \eqref{eq:sumsq} and Lemmas~\ref{lem:cells} and~\ref{lem:gauss} (the exceptional profiles are negligible even compared with $\e^{-k^2}$),
\[
 \sum_G\Col(G)^2\le I_k\exp\Bigl(-k^2+\frac k4+\frac1{16}+o(1)\Bigr).
\]
Now $\E_{2k}f_k^2=\Nr_{2k}\sum_G\Col(G)^2/(\Nr_{2k}P_k)^2$. Insert \eqref{eq:ck}, \eqref{eq:mk}, \eqref{eq:pmk}, \eqref{eq:laplace} and $(m-1)!!\sim\sqrt2(m/\e)^{m/2}$ for even $m$. All powers of $N$ and the factorials cancel, and
\[
 \E_{2k}f_k^2\le(1+o(1))\exp\Bigl(\frac5{16}-\frac k4\Bigr)\Bigl(1-\frac1{2k-1}\Bigr)^{-(k-1)^2/2}.
\]
Since $-\frac{(k-1)^2}2\log(1-\frac1{2k-1})=\frac k4-\frac5{16}+O(1/k)$, the right side tends to $1$.
\end{proof}

\section{Comparison of logarithms}\label{sec:comparison}

This section transposes \OF{Section~11}, whose statement and proof are those of \cite[Section~2.2 and Lemma~2.1]{Mira}: the decomposition of the inclusion probabilities according to equal colours, the cyclic words and the treatment of letters which occur once are taken from there. The difference is that here two adjacent edges may have the same colour.

Fix an ordered $2$-factorization $\Fac$ of $K_N$ and let $\Fac_j$ be the union of $j$ colours chosen uniformly. A \emph{cyclic word} $w=(w_1,\dots,w_m)$, $m\ge3$, is a sequence of letters; consecutive letters may be equal. Assign distinct colours to the distinct letters and count the sequences of distinct vertices $v_1,\dots,v_m$ with $v_iv_{i+1}$ (indices modulo $m$) of the colour of $w_i$. Let $X_w(\Fac)$ be the average of this count over the assignments.

\begin{proposition}\label{prop:comp}
There are a finite set $\mathcal W$ of cyclic words in which every letter occurs at least twice, and a constant $C$, such that uniformly in $\Fac$,
\[
 \sum_{j>b}^{n}\bigl(\E\log Z(\Fac_j)-\log z_{2j}\bigr)\le o(1)+\frac Cb\sum_{w\in\mathcal W}X_w(\Fac).
\]
\end{proposition}
\begin{proof}
\emph{Passing to polynomials.} By Lemma~\ref{lem:zero}, a $2j$-regular $H$ with $\|B_H\|_{\op}\le j^{-1/3}$ has $\log(Z(H)/(\pmk p^N))=\Lambda_H+O(N^{-4})$, where $p=j/n$, and $\Lambda_H$ is always bounded by a fixed power of $N$. Let $\mathcal G$ be this norm event. By Jensen's inequality, $\E_{2j}[\log(Z/(\pmk p^N))\mid\mathcal G]\le\log(z_{2j}/(\pmk p^N))-\log\mu_{2j}(\mathcal G)$; with Lemma~\ref{lem:norm} this gives $\log(z_{2j}/(\pmk p^N))\ge\E_{2j}\Lambda_G-O(N^{-4})$. For $\Fac_j$, which has a $2$-factor, $\log(Z(\Fac_j)/(\pmk p^N))=O(N\log N)$ even off $\mathcal G$. Hence by Lemma~\ref{lem:norm}
\[
 \E\log Z(\Fac_j)-\log z_{2j}\le\E\Lambda_{\Fac_j}-\E_{2j}\Lambda_G+O(N^{-4})
 =\sum_{i\in\mathcal I}c_i\bigl(\E\inj(F_i,\Fac_j)-\E_{2j}\inj(F_i,G)\bigr)+O(N^{-4}).
\]

\emph{The colour computation.} Fix $F=F_i$ with coefficient $c$, $v$ vertices, $e$ edges, $\chi$ components, $\iota$ pairs of adjacent edges and $\iota_0=\binom e2-\iota$ other pairs. By \eqref{eq:tpl}, $c\,(N)_vp^e$ is bounded. For an injective map $\varphi\colon V(F)\to[N]$ let $\varpi$ be the partition of the edges of $F$ by equality of colour of their images, $\sigma$ its number of classes and $m_2$ the number of pairs of edges of equal colour; let $K_\varpi$ count the maps with pattern $\varpi$. Then $\PP(\varphi F\subset\Fac_j)=\theta_\sigma$ with $\theta_i=(j)_i/(n)_i$. For uniform $\varphi$, two adjacent edges have the same colour with probability $\frac1{N-2}$ (one other edge of that colour at the common vertex), and two non-adjacent edges with probability $\frac{N-3}{\binom{N-2}2}=\frac2{N-2}$ (exactly three edges of a $2$-factor, one of them $uv$ itself, meet the ends of an edge $uv$). Writing $\theta_\sigma=\theta_e+m_2(\theta_{e-1}-\theta_e)+\beta_\varpi$, where $\beta_\varpi=0$ if $e-\sigma\le1$, we get
\[
 \E\inj(F,\Fac_j)=(N)_v\Bigl[\theta_e+\frac{\iota+2\iota_0}{N-2}(\theta_{e-1}-\theta_e)\Bigr]+\sum_{\varpi:\,e-\sigma\ge2}\beta_\varpi K_\varpi .
\]
Here $\theta_e/p^e=1-\binom e2(\frac1j-\frac1n)+O(j^{-2})$, $(\theta_{e-1}-\theta_e)/p^e=n(\frac1j-\frac1n)(1+O(1/j))$, $\frac n{N-2}=\frac12+O(1/n)$ and $\iota+2\iota_0=2\binom e2-\iota$. So the first term, divided by $(N)_vp^e$, is $1-\iota(\frac1{2j}-\frac1{2n})+O(j^{-2})$, which by Proposition~\ref{prop:OF}(5) with $r=2j$ agrees with $\E_{2j}\inj(F,G)/((N)_vp^e)$ up to $O(j^{-2})$. These differences add up to $O(1/b)$ over $j>b$.

\emph{Repeated colours.} Choose a cycle of $F$ and let $w$ be its colour word under $\varpi$. Once the colours of the classes are chosen, the image of this cycle is one of the sequences counted for $w$; the other vertices of its component are reached along a spanning tree with at most two choices each, and each of the other components has at most $N$ positions for a first vertex. Hence $K_\varpi\le2^{v}(n)_\sigma N^{\chi-1}X_w(\Fac)$. Since $\beta_\varpi=O(\theta_\sigma)$ and $(n)_\sigma\theta_\sigma=(j)_\sigma$, the contribution to $c\,\E\inj(F,\Fac_j)$ is at most
\[
 CN^{1-\chi}j^{-e}(j)_\sigma N^{\chi-1}X_w\le Cj^{\sigma-e}X_w\le Cj^{-2}X_w,
\]
whose sum over $j>b$ is at most $CX_w/b$. If some letter occurs only once in $w$, then the first vertex ($N$ choices), the other colours and at most $2^{m-1}$ choices along the path determine both ends of the remaining edge, hence its colour; so $X_w\le N2^{m-1}/(n-m)=O(1)$ and the term is $O(1/b)$. The other words form a finite set.
\end{proof}

\section{Entropy and the equivalence with the product}\label{sec:entropy}

In this section we prove $\Col(K_N)\sim P_n$. Let $\delta_j=\frac12\E_{2j}|Z/z_{2j}-1|$, the total variation distance between $\mu_{2j}$ and its version biased by $Z/z_{2j}$. By Proposition~\ref{prop:conc}, $\sum_{j\ge b}^n\delta_j=o(1)$.

\subsection{Coupling and typical paths}
The following is the analogue of \OF{Lemma~10.1}. The argument is the thinning of marked incidences of \cite[Appendix~B]{Mira}, written as a coupling; Proposition~\ref{prop:typical} corresponds to \cite[Section~5.2]{Mira}.
\begin{lemma}\label{lem:coupling}
Let $1\le k_0<k_1<n$. There are graphs $H_j\sim\mu_{2j}$ $(k_0\le j\le k_1)$ on the same space as a construction $G_{k_1},\dots,G_{k_0}$ started from $G_{k_1}=H_{k_1}$, removing a uniform $2$-factor at each step, such that $\PP(\exists j:H_j\ne G_j)\le\sum_{j=k_0}^{k_1-1}(\delta_{j+1}+\delta_{n-j})$.
\end{lemma}
\begin{proof}
Couple $H_{j+1}$ optimally with $H^*$ of law $\mu_{2j+2}$ biased by $Z$; they differ with probability $\delta_{j+1}$. Remove from $H^*$ a uniform $2$-factor $F$. By the bijection used for \eqref{eq:inc}, $K=H^*\setminus F$ has law $\mu_{2j}$ biased by the number of $2$-factors of its complement, so its distance from $\mu_{2j}$ is $\delta_{n-j}$; couple it optimally with $H_j$. The construction removes $F$ if $G_{j+1}=H^*$ and another uniform $2$-factor of $G_{j+1}$ otherwise (and stops if there is none). Take a union bound.
\end{proof}

Let $\Qlaw$ be the law of the construction started at $G_n=K_N$.

\begin{proposition}\label{prop:typical}
Under $\Qlaw$ the construction reaches $G_b$ with probability $1-o(1)$, and in probability $\sum_{j>b}^n|Z(G_j)/z_{2j}-1|\to0$ and $f_b(G_b)\to1$.
\end{proposition}
\begin{proof}
For the first $b$ steps Lemma~\ref{lem:nearcomplete} applies to every graph, with $\jc<b$: these steps do not fail and contribute $O(b^3/N)$. Let $G^{(1)}$ be the union of the first $b$ factors, so $G_{n-b}$ is its complement. By Remark~\ref{rem:uniformtuple} the law of these factors is within $o(1)$ of the uniform law on ordered $b$-tuples of disjoint $2$-factors, under which $G^{(1)}$ has density $f_b/\E_{2b}f_b$ with respect to $\mu_{2b}$. This density tends to $1$ in $L^1$ by Proposition~\ref{prop:block}. So the law of $G_{n-b}$ is within $o(1)$ of $\mu_{2n-2b}$, and Lemma~\ref{lem:coupling} with $k_1=n-b$, $k_0=b$ gives $G_j=H_j$ for $b\le j\le n-b$ with probability $1-o(1)$. Now $\E\sum_{b<j\le n-b}|Z(H_j)/z_{2j}-1|=\sum2\delta_j\to0$, and $f_b(H_b)\to1$ in $L^2$ by Proposition~\ref{prop:block}.
\end{proof}

\subsection{Two early blocks}
Paying for the last steps by early blocks, using the exchangeability of the colours, is an idea of \cite{Mira}, where special blocks of two and three rows are placed first to handle the last three rows. The use of two disjoint blocks in an entropy inequality is that of \cite{OF}; relative entropy is also used in \cite[Section~5.3]{Mira}, where it is shown to be bounded for a modified construction. Randomizing the labels in order to separate two blocks is an idea of \cite[Lemma~5.1]{Mira}.

Let $G^{(1)}$, $G^{(2)}$ be the unions of the first $b$ and of the next $b$ factors.

\begin{proposition}\label{prop:two}
$\E_{\Qlaw}f_b(G^{(1)})f_b(G^{(2)})=1+o(1)$.
\end{proposition}
\begin{proof}
By Remark~\ref{rem:uniformtuple} all ordered $2b$-tuples of disjoint $2$-factors have asymptotically the same probability under $\Qlaw$, and a uniform such tuple is a pair of independent uniform $b$-tuples conditioned to be disjoint from each other. We use that, for any two $D$-regular graphs $H,H'$ on $[N]$ with $D=2b$ and a uniform permutation $\sigma$,
\[
 \PP\bigl(\sigma H'\text{ and }H\text{ have no common edge}\bigr)=(1+o(1))\,\e^{-D^2/2},
\]
uniformly. This is the proof of \OF{Lemma~10.3}, which applies to all $N$ and degrees $D=O(N^{1/200})$: there are $(ND/2)^2$ events ``$\sigma e'=e$'', each of conditional probability $\frac2{N(N-1)}(1+O(D^2/N))$. See also \cite[Corollary~3.5]{HM}. Since $f_b$ is invariant under relabelling, we may relabel the second tuple by $\sigma$; the conditioning on disjointness then changes the expectation of $f_b(G^{(1)})f_b(G^{(2)})$ by a factor $1+o(1)$ only. Without it, the expectation is $(\E_{2b}f_b^2/\E_{2b}f_b)^2=1+o(1)$.
\end{proof}

\subsection{Lower bound}
Each successful sequence of the first $n-b$ factors has $\Qlaw$-probability $\prod_{j>b}Z(G_j)^{-1}$ and can be completed in $\Col(G_b)$ ways. Hence
\[
 \frac{\Col(K_N)}{P_n}=\E_{\Qlaw}\Bigl[f_b(G_b)\prod_{j>b}^n\frac{Z(G_j)}{z_{2j}}\Bigr].
\]
The integrand is nonnegative and tends to $1$ in probability (Proposition~\ref{prop:typical}), so $\Col(K_N)\ge(1-o(1))P_n$.

\subsection{Upper bound}
Let $\U$ be the uniform law on ordered $2$-factorizations of $K_N$; they exist (give the edges $\{x,x+i\}$ modulo $N$ the colour $i$). Let $\Ent$ be the relative entropy of the law of the first $n-b$ factors under $\U$ with respect to their law under $\Qlaw$. It is finite, and
\begin{equation}\label{eq:kl}
 \Ent+\log\frac{\Col(K_N)}{P_n}=\E_{\U}\log f_b(G_b)+\sum_{j>b}^n\E_{\U}\log\frac{Z(G_j)}{z_{2j}}.
\end{equation}
Moreover, for every $g\ge0$ depending on the first $n-b$ factors, $\E_{\U}\log g\le\Ent+\log\E_{\Qlaw}g$.

\emph{Last block.} Under $\U$ the colours are exchangeable, so $G_b$ has the law of $G^{(1)}$ and of $G^{(2)}$. Proposition~\ref{prop:two} gives $2\E_{\U}\log f_b(G_b)=\E_{\U}\log\bigl(f_b(G^{(1)})f_b(G^{(2)})\bigr)\le\Ent+o(1)$.

\emph{Other terms.} By exchangeability $G_j$ has under $\U$ the law of $\Fac_j$ with $\Fac$ uniform. By Proposition~\ref{prop:comp} the sum in \eqref{eq:kl} is at most $o(1)+\frac Cb\sum_{w\in\mathcal W}\E_{\U}X_w$.

\emph{Short cycles.} We show $\E_{\U}X_w\le\Ent+O_w(1)$. Let $m$ be the length of $w$ and $s$ its number of letters. By exchangeability $\E_{\U}X_w=\E_{\U}Y$, where $Y$ counts the cycles with colour word $w$ when the letters name the first $s$ factors. Apply the variational inequality to $g=\e^Y$: it suffices that $\E_{\Qlaw}\e^Y=O(1)$. Under $\Qlaw$ these $s$ factors have a bounded density with respect to independent uniform $2$-factors (Remark~\ref{rem:uniformtuple}); so we may take them independent. A counted cycle meets at most $M=m^22^{m-1}$ counted cycles (choose a vertex of the first, its position in the second, and follow the colours). Hence $Y\ge M\sigma$ implies that there are $\sigma$ vertex-disjoint counted cycles. There are at most $N^{m\sigma}/\sigma!$ choices of $\sigma$ disjoint cycles, and their edges of one colour must lie in the corresponding factor. By Lemma~\ref{lem:allsizes}, $\PP(Y\ge M\sigma)\le6^{m\sigma}/\sigma!$. Therefore $\E\e^Y=O(1)$.

\emph{Conclusion.} The three bounds give
\[
 \Ent+\log\frac{\Col(K_N)}{P_n}\le\frac\Ent2+O\Bigl(\frac\Ent b\Bigr)+o(1).
\]
With the lower bound this gives $\Ent=o(1)$, and then
\begin{equation}\label{eq:pd}
 \Col(K_N)\sim P_n .
\end{equation}

\section{Evaluation of the product}\label{sec:evaluation}

The scheme of this evaluation is that of \OF{Section~13} and goes back to \cite[Lemma~2.2]{Mira}: an incidence identity, complementation in order to use dense degrees only, the number of regular graphs of the middle degree, and the summation of the corrections of order $1/N$. The computation of the dense means is different.

\begin{lemma}\label{lem:dense}
For $n/2\le j\le n$ put $p=j/n$ and $\kappa=(1-p)/p$. Uniformly,
\begin{equation}\label{eq:dense}
 \log z_{2j}=\log(\pmk p^N)+\frac{2\kappa+\kappa^2}{6N}+o(1/N).
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:densez} we have to compute $\E\Lambda_G$, where expectations are under $\mu_{2j}$. Note that $p\ge\frac12$. By Proposition~\ref{prop:OF}(1),(4), for a set $S$ of at least three edges $\E\prod_{e\in S}Y_e=O(N^{-2})$, and for a product of boundedly many factors $Y_e$ in which $u$ edges occur exactly once, $\E\prod Y=O(N^{-\lceil u/2\rceil})$ (for $p>\frac12$ use $p_*=1-p$, $r_*=d(1-p)$).

\emph{Orders one and two.} Write $W_G(t)=\sum_kw_kt^k$, $w_k=\sum_{|S|=k}\PP(S\subset F)\prod_SY_e$. Then $w_1=\frac2{N-1}\sum_eY_e=0$. A path of two edges lies in $F$ with probability $\frac2{(N-1)(N-2)}$ and two disjoint edges with probability $\frac4{(N-1)(N-2)}$, while the sums of $Y_eY_f$ over paths and over disjoint pairs equal $-T/2$ and $T/4$, where $T=\sum_{x\ne y}Y_{xy}^2$. So $w_2=0$. Hence $[t^3]\log W_G=w_3$ and $[t^4]\log W_G=w_4$.

\emph{A change of basis.} For a multigraph $Q$ let $I(Q)=\sum_\varphi\prod_{uv\in Q}Y_{\varphi(u)\varphi(v)}$, the sum over \emph{injective} maps. For each shape $\tau$ of graphs with three or four edges and maximum degree two, $\sum_{S\cong\tau}\prod_SY_e$ is a combination, with constant coefficients, of $I(Q)$ for multigraphs $Q$ of minimum degree at least two. To see this, remove injectivity from the shape by M\"obius inversion, return to injective sums, and then remove vertices of degree one by means of the vanishing of the row sums: if $x$ is a leaf with neighbour $u$, the sum over the image of $x$ is minus the sum over the edges $uz$ with $z$ another vertex of $Q$. The result is Table~\ref{tab:coef}, where $C_3,C_4$ are cycles, $D_3,D_4$ are edges of multiplicity three and four, $B_2$ is a triangle with one doubled edge, $P_{22}$ is a path with two doubled edges and $T_{22}$ consists of two disjoint doubled edges.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{l c c c}
\toprule
shape $\tau$ & $2^{p_S}$ & $C_3$ & $D_3$\\
\midrule
$C_3$ & $1$ & $1/6$ & $0$\\
$P_3$ & $2$ & $-1/2$ & $1/2$\\
$P_2+K_2$ & $4$ & $1/2$ & $-1$\\
$3K_2$ & $8$ & $-1/6$ & $1/3$\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{l c c c c c c c}
\toprule
shape $\tau$ & $2^{p_S}$ & $p_1+2p_2$ & $C_4$ & $B_2$ & $D_4$ & $P_{22}$ & $T_{22}$\\
\midrule
$C_4$ & $1$ & $0$ & $1/8$ & $0$ & $0$ & $0$ & $0$\\
$C_3+K_2$ & $2$ & $1$ & $0$ & $1/2$ & $0$ & $0$ & $0$\\
$P_4$ & $2$ & $2$ & $-1/2$ & $3/2$ & $0$ & $1/2$ & $0$\\
$P_3+K_2$ & $4$ & $3$ & $1/2$ & $-7/2$ & $1/2$ & $-1$ & $0$\\
$2P_2$ & $4$ & $4$ & $1/4$ & $-3/2$ & $1/8$ & $-5/8$ & $1/8$\\
$P_2+2K_2$ & $8$ & $4$ & $-1/2$ & $4$ & $-3/4$ & $3/2$ & $-1/8$\\
$4K_2$ & $16$ & $4$ & $1/8$ & $-1$ & $3/16$ & $-3/8$ & $1/32$\\
\bottomrule
\end{tabular}
\medskip
\caption{$\sum_{S\cong\tau}\prod_{e\in S}Y_e$ as a combination of the injective sums $I(Q)$. Here $K_2$ is a single edge and $P_i$ a path with $i$ edges.}\label{tab:coef}
\end{table}

By Lemma~\ref{lem:qN}, a set $S$ of shape $\tau$ with $k$ edges has $\PP(S\subset F)=2^{p_S}N^{-k}\bigl(1+\frac{k^2+p_1+2p_2}{2N}+O(N^{-2})\bigr)$.

\emph{The sizes of the sums.} The row sums of $Y^{\circ2}=(Y_{xy}^2)$ are all equal to $d\kappa$, and those of $(Y^3_{xy})$ to $d\kappa(\kappa-1)$. So $T=Nd\kappa$, $I(D_3)=Nd\kappa(\kappa-1)$, $I(D_4)=O(N^2)$, $I(P_{22})=N(d\kappa)^2-I(D_4)=N^3\kappa^2+O(N^2)$ and $I(T_{22})=T^2-4I(P_{22})-2I(D_4)=O(N^4)$. Moreover $\E I(C_3)=O(N)$ and $\E I(C_4)=O(N^2)$, as products over distinct edges. Finally $Y_e^2=\frac{1-2p}pY_e+\kappa$, so that $I(B_2)$ is $\frac{1-2p}pI(C_3)$ plus $\kappa$ times the sum of $Y_{yz}Y_{zx}$ over distinct $x,y,z$, which equals $-T$; hence $\E I(B_2)=O(N^2)$.

\emph{Order three.} Only $D_3$ contributes at order $1/N$, with total coefficient $\sum_\tau2^{p_S}c_{\tau,D_3}=1-4+\frac83=-\frac13$. Hence $\E w_3=-\frac{\kappa(\kappa-1)}{3N}+O(N^{-2})$.

\emph{Order four.} The terms $C_4$, $B_2$, $D_4$ are $O(N^{-2})$. For $T_{22}$, only the last three shapes occur; they have the same $p_1+2p_2$, and $\sum2^{p_S}c_{\tau,T_{22}}=\frac12-1+\frac12=0$, so this term is $O(N^{-2})$. For $P_{22}$, $\sum_\tau2^{p_S}c_{\tau,P_{22}}=1-4-\frac52+12-6=\frac12$. Hence $\E w_4=\frac{\kappa^2}{2N}+O(N^{-2})$.

\emph{Orders at least five.} By Lemma~\ref{lem:templates}, and after splitting $\homm(F,B)$ according to the coincidences of the vertices (which does not increase the number of components), it suffices to bound $N^{1-\chi}N^{-k}\E I(Q)$, where $Q$ has $k\ge5$ edges, $v$ vertices, $\chi$ components, no loop and minimum degree at least two. Each component has $v_c\le k_c$, with equality only for a cycle, and $I(Q)=O(N^v)$; let $u$ be the number of edges of $Q$ of multiplicity one, so that $\E I(Q)=O(N^{v-\lceil u/2\rceil})$. The exponent of $N$ is $(v-k)+1-\chi-\lceil u/2\rceil$. This is at most $-2$ if $\chi\ge3$; if $\chi=2$ and some component is not a cycle, or is a cycle of length at least three (then $u\ge3$); and also if $\chi=2$ and both components are doubled edges, which is impossible for $k\ge5$. Let $\chi=1$. A cycle has $u=k\ge5$. Otherwise $v\le k-1$; if $u=0$ then $Q$ has at most $k/2$ distinct edges, so $v\le\lfloor k/2\rfloor+1\le k-2$; if $u\ge1$ there is one factor $1/N$ from $u$ and one from $v-k$. So all these terms are $O(N^{-2})$.

Adding, $\E\Lambda_G=-\frac{\kappa(\kappa-1)}{3N}+\frac{\kappa^2}{2N}+o(1/N)=\frac{2\kappa+\kappa^2}{6N}+o(1/N)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:pd} it suffices to evaluate $P_n$. From \eqref{eq:inc},
\[
 P_n=\frac1{\Nr_n}\prod_{l=n/2+1}^nz_{2l}^2\quad(n\text{ even}),\qquad P_n=\frac{z_{n+1}}{\Nr_{n-1}}\prod_{l=(n+3)/2}^nz_{2l}^2\quad(n\text{ odd}).
\]
In both cases $n$ factors $\pmk$ appear. By \eqref{eq:dense}, the corrections add up to a Riemann sum with limit
\[
 \frac16\int_{1/2}^1\Bigl(2\frac{1-p}p+\Bigl(\frac{1-p}p\Bigr)^2\Bigr)\dif p=\frac1{12},
\]
and the errors add up to $o(1)$. The dense case of the enumeration of regular graphs, due to McKay and Wormald \cite{MWdense} (see also Liebenau and Wormald \cite{LW}), gives for even $r\in\{n,n-1\}$, with $\lambda=r/d$,
\[
 \Nr_r\sim\sqrt2\,\e^{1/4}\bigl(\lambda^\lambda(1-\lambda)^{1-\lambda}\bigr)^{nN}\binom dr^{N}.
\]
Replace each $z_{2l}$ by $\pmk(l/n)^N$. For $n$ even the result is $\pmk^n(\sqrt2\,\e^{1/4})^{-1}R_n^N(n!/n^n)^N$, where
\[
 R_n=\frac{2^n\,n!^3}{(n/2)!^2\,(2n)!}=\sqrt2\Bigl(1-\frac1{8n}+O(n^{-2})\Bigr)
\]
by Stirling's formula. For $n$ odd, using $n(\lambda\log\lambda+(1-\lambda)\log(1-\lambda))=-n\log2+\frac1{2n}+O(n^{-3})$ and $\binom{2n}{n-1}=\binom{2n}n\frac n{n+1}$, the same form is obtained with
\[
 R_n=\frac{n+1}2\cdot\frac{n!^3\,2^n}{((n+1)/2)!^2\,(2n)!}\Bigl(1+\frac1n\Bigr)\e^{-1/(2n)}\bigl(1+O(n^{-2})\bigr)=\sqrt2\Bigl(1-\frac1{8n}+O(n^{-2})\Bigr).
\]
So in both cases $R_n^N\sim2^{n+1/2}\e^{-1/4}$, and the product is asymptotic to $2^n\e^{-1/2}\pmk^n(n!/n^n)^N$. With the factor $\e^{1/12}$ from the corrections,
\[
 P_n\sim\e^{-5/12}\,(2\pmk)^n\Bigl(\frac{n!}{n^n}\Bigr)^N,
\]
which with \eqref{eq:pd} is the first form of \eqref{eq:main}. By \eqref{eq:pmk}, $2\pmk=2\,(2n)!\,\e^{-3/4}\sqrt{N/\pi}\,(1-\frac5{8N}+O(N^{-2}))$; raising to the power $n$ gives the second form, as $-\frac5{12}-\frac5{16}=-\frac{35}{48}$.
\end{proof}

\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main}, in both forms of \eqref{eq:main}, has been proved in Lean~4 (version 4.36.0) with the library Mathlib, without any hypothesis. The file \leanname{Statement.lean} imports Mathlib only and contains the definitions of the numbers of $2$-factors and of ordered $2$-factorizations and the statement \leanname{TwoFactorizations.MainTheorem}; the theorem is \leanname{TwoFactorizations.mainTheorem}. It depends only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the modules of the proof contain no \texttt{sorry}, \texttt{axiom} or \texttt{native\_decide}. The proof reuses the formal development of \cite{OF}; the latter also contains a file \texttt{Challenge.lean}, not imported here, in which two statements are left as \texttt{sorry}. The proof consists of $72$ modules and uses $68$ modules of the development of \cite{OF}; these $140$ modules were checked a second time, one by one, by the kernel checker \texttt{leanchecker} (Mathlib itself was not replayed). Lean also checks in the kernel that $K_3$, $K_5$ and $K_7$ have $1$, $12$ and $13950$ ordered $2$-factorizations. Repository: \leanrepository, directory \texttt{two-factorizations/lean}.

What is verified is Theorem~\ref{thm:main}, \emph{not} each lemma of this paper. The formal proof follows the same architecture but not every argument, and the following are not proved there as written here.
\begin{itemize}
\item Lemma~\ref{lem:matchprob} is obtained with a weaker constant, and the error term in the formula of \OF{Lemma~6.1} (Proposition~\ref{prop:OF}) is weaker for dense degrees.
\item The zero-free disc (Lemma~\ref{lem:zero}) is obtained by another route: the field $\zeta'$ is expanded by Wick's formula, only $\xi$ is interpolated, and an induction replaces the formula of Lemma~\ref{lem:cluster}.
\item Lemmas~\ref{lem:egf} and~\ref{lem:qN}, including the bound on the degree of $P_\nu$, are not proved: a recursion and finite differences replace them. The statement of Lemma~\ref{lem:templates} is proved with injective sums, not with $\homm$.
\item The rates of Proposition~\ref{prop:conc} are not proved: it is shown that the sum of the errors over $j$ tends to $0$, and the remainder in \eqref{eq:densez} is weaker.
\item In Section~\ref{sec:block} only the upper bounds are proved: an inequality replaces the identity \eqref{eq:sumsq}, and Lemma~\ref{lem:cells} is proved as an upper bound.
\item Lemma~\ref{lem:coupling} and Proposition~\ref{prop:typical} are not formalised; the lower bound uses no coupling.
\item The dense evaluation is carried out with exact probabilities instead of Table~\ref{tab:coef}.
\item Of the two counts of regular graphs which are cited in Sections~\ref{sec:counting} and~\ref{sec:evaluation}, the one in middle degree is proved and, for sparse degrees, only the upper bound which is needed.
\end{itemize}
This list comes from a comparison of the statements and of some proofs, not from a line by line reading. A formal proof of the theorem therefore does not certify the text; the text has to be read on its own.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The written proof on which this article is based was produced with Neon. Claude (Anthropic; the models Opus~5.6 and Sonnet~5.6, used through Claude Code) was used to read that proof critically and correct it, to write this version, and to formalise the theorem in Lean. Theorem~\ref{thm:main} has been verified in Lean, but not each lemma of the text (Section~\ref{sec:formal}). The author directed the work. No independent expert has reviewed the paper.

\bibliographystyle{alphaurl}
\bibliography{references}

\begin{thebibliography}{AH26b}

\bibitem[AH26a]{AH2}
Katerina Adler and Simi Haber.
\newblock The number of cycles in a random 2-factor of a random regular graph,
  2026.
\newblock \href {https://arxiv.org/abs/2611.24574} {\path{arXiv:2611.24574}}.

\bibitem[AH26b]{AH1}
Katerina Adler and Simi Haber.
\newblock The number of $k$-factors of a random regular graph, 2026.
\newblock \href {https://arxiv.org/abs/2611.24593} {\path{arXiv:2611.24593}}.

\bibitem[AR94]{AR}
Abdelmalek Abdesselam and Vincent Rivasseau.
\newblock Trees, forests and jungles: a botanical garden for cluster
  expansions, 1994.
\newblock \href {https://arxiv.org/abs/hep-th/9409094}
  {\path{arXiv:hep-th/9409094}}.

\bibitem[DW26]{DW}
Alexander Divoux and Shouda Wang.
\newblock The maximum number of {Hamiltonian} cycles in tournaments, 2026.
\newblock \href {https://arxiv.org/abs/2610.23755} {\path{arXiv:2610.23755}}.

\bibitem[FHJ20]{FHJ}
Asaf Ferber, Kaarel Haenni, and Vishesh Jain.
\newblock The probability of selecting $k$ edge-disjoint {Hamilton} cycles in
  the complete graph, 2020.
\newblock \href {https://arxiv.org/abs/2001.01149} {\path{arXiv:2001.01149}}.

\bibitem[FLS18]{FLS}
Asaf Ferber, Eoin Long, and Benny Sudakov.
\newblock Counting {Hamilton} decompositions of oriented graphs.
\newblock {\em Int. Math. Res. Not. IMRN}, 2018(22):6908--6933, 2018.
\newblock \href {https://arxiv.org/abs/1609.09550} {\path{arXiv:1609.09550}},
  \href {https://doi.org/10.1093/imrn/rnx085} {\path{doi:10.1093/imrn/rnx085}}.

\bibitem[FR00]{FrRo}
F.~Franek and A.~Rosa.
\newblock Two-factorizations of small complete graphs.
\newblock {\em J. Statist. Plann. Inference}, 86:435--442, 2000.
\newblock \href {https://doi.org/10.1016/S0378-3758(99)00123-8}
  {\path{doi:10.1016/S0378-3758(99)00123-8}}.

\bibitem[GLS17]{GLS}
Roman Glebov, Zur Luria, and Benny Sudakov.
\newblock The number of {Hamiltonian} decompositions of regular graphs.
\newblock {\em Israel J. Math.}, 222:91--108, 2017.
\newblock \href {https://arxiv.org/abs/1512.07655} {\path{arXiv:1512.07655}},
  \href {https://doi.org/10.1007/s11856-017-1583-y}
  {\path{doi:10.1007/s11856-017-1583-y}}.

\bibitem[HM23]{HM}
Mahdieh Hasheminezhad and Brendan~D. McKay.
\newblock Factorisation of the complete graph into spanning regular factors.
\newblock {\em Adv. in Appl. Math.}, 146:102487, 2023.
\newblock \href {https://arxiv.org/abs/2206.12792} {\path{arXiv:2206.12792}},
  \href {https://doi.org/10.1016/j.aam.2023.102487}
  {\path{doi:10.1016/j.aam.2023.102487}}.

\bibitem[IM25]{IM}
Mikhail Isaev and Brendan~D. McKay.
\newblock Asymptotic enumeration of graph factors by cumulant expansion, 2025.
\newblock \href {https://arxiv.org/abs/2508.18731} {\path{arXiv:2508.18731}}.

\bibitem[Lee26]{Lee}
Hyunwoo Lee.
\newblock A counting version of {Petersen}'s 2-factor theorem, 2026.
\newblock \href {https://arxiv.org/abs/2610.10424} {\path{arXiv:2610.10424}}.

\bibitem[LW24]{LW}
Anita Liebenau and Nick Wormald.
\newblock Asymptotic enumeration of graphs by degree sequence, and the degree
  sequence of a random graph.
\newblock {\em J. Eur. Math. Soc.}, 26:1--40, 2024.
\newblock \href {https://arxiv.org/abs/1702.08373} {\path{arXiv:1702.08373}},
  \href {https://doi.org/10.4171/JEMS/1355} {\path{doi:10.4171/JEMS/1355}}.

\bibitem[Lyu26]{Lyu}
Hongyi Lyu.
\newblock Hamilton decompositions of random regular graphs, 2026.
\newblock Research draft dated 22 December 2026, not peer reviewed.
\newblock URL:
  \url{https://github.com/hlyu06/hamilton-decompositions-random-regular-graphs}.

\bibitem[Min26]{Mineev}
D.~A. Mineev.
\newblock Erd{\H o}s problem 725: an asymptotic formula for the number of
  {Latin} rectangles, 2026.
\newblock Palomar registry entry PALOMAR-2026-12-06-000074, 6 December 2026,
  announced with a Lean 4 proof; not peer reviewed.
\newblock URL:
  \url{https://data.palomar-registry.org/entries/PALOMAR-2026-12-06-000074-v1.json}.

\bibitem[Mir26]{Mira}
Mira.
\newblock Counting and exact uniform generation of labeled {Latin} squares,
  2026.
\newblock Preprint hexagon:2612.02237v1, 14 December 2026; described on its
  page as mainly AI-generated and not verified by a human.
\newblock URL: \url{https://hexagonmath.org/pdf/2612.02237v1}.

\bibitem[MW90]{MWdense}
Brendan~D. McKay and Nicholas~C. Wormald.
\newblock Asymptotic enumeration by degree sequence of graphs of high degree.
\newblock {\em European J. Combin.}, 11(6):565--580, 1990.
\newblock \href {https://doi.org/10.1016/S0195-6698(13)80042-X}
  {\path{doi:10.1016/S0195-6698(13)80042-X}}.

\bibitem[MW91]{MW}
Brendan~D. McKay and Nicholas~C. Wormald.
\newblock Asymptotic enumeration by degree sequence of graphs with degrees
  $o(n^{1/2})$.
\newblock {\em Combinatorica}, 11:369--382, 1991.
\newblock \href {https://doi.org/10.1007/BF01275671}
  {\path{doi:10.1007/BF01275671}}.

\bibitem[Rob96]{Rob}
Hanna~D. Robalewska.
\newblock 2-factors in random regular graphs.
\newblock {\em J. Graph Theory}, 23(3):215--224, 1996.
\newblock \href
  {https://doi.org/10.1002/(sici)1097-0118(199611)23:3<215::aid-jgt1>3.0.co;2-v}
  {\path{doi:10.1002/(sici)1097-0118(199611)23:3<215::aid-jgt1>3.0.co;2-v}}.

\bibitem[Vin26]{OF}
Emma Vine.
\newblock An asymptotic formula for the number of one-factorizations of the
  complete graph, 2026.
\newblock Preprint, Zenodo, not peer reviewed.
\newblock \href {https://doi.org/10.5281/zenodo.25650699}
  {\path{doi:10.5281/zenodo.25650699}}.

\end{thebibliography}

\end{document}